\documentclass[12pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[paperwidth=170mm,paperheight=240mm,left=22mm,right=22mm,top=22mm,bottom=23mm,headheight=16pt,headsep=5mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,xcolor,fancyhdr}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{16,49,74}
\definecolor{bluegreen}{RGB}{0,96,101}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=bluegreen,urlcolor=bluegreen,pdftitle={Separating the tracial and fractional Haemers bounds},pdfauthor={David Ganz},pdfsubject={Graph bounds, matrix rank and computability},pdfcreator={LaTeX}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\tr}{\mathrm{tr}}
\newcommand{\qc}{\mathrm{qc}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\art}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\color{ink}\bfseries Separating the tracial and\\[4pt]fractional Haemers bounds\par}
\medskip
{\large David Ganz\par}
\end{center}
\begin{abstract}
We construct a finite graph whose independence number, Shannon capacity, Lov\'asz number, tracial Haemers bound and commuting quantum chromatic number of the complement are all three, while the fractional Haemers bound is strictly larger over every field. The ratio of the complex fractional and tracial bounds is unbounded even on Cayley graphs of alternating groups.

We prove that equality of these two bounds on all graphs is equivalent to simultaneous approximation of ranks of noncommutative polynomial matrices in type $\mathrm{II}_1$ factors with separable predual. The separation follows using the non-hyperlinear group construction of Alekseev, Liu and Thom and the linear soficity obstruction of Bachner.

We also prove that equality of the two bounds is $\Pi^0_2$-complete. At every fixed rational threshold above two the reduction keeps the tracial value equal to the threshold, and in the equality case no finite fit attains this value. This part uses the multiplication tables of Grenfell and the linear game theorem of Fu, Yu, Zhang and Zhao.
\end{abstract}
\section{Introduction}\label{intro}

The rank of a block matrix can bound a communication rate even when its entries have little to do with the channel. In a graph of confusable letters one places identity matrices on the diagonal and zero blocks on pairs that the receiver can distinguish. The remaining blocks are free. Each independent set then gives an identity submatrix, and tensor products repeat the argument at every block length. This is the starting point for the fractional version of Haemers' bound \cite{shannon,haemers,blasiak,bukh}.

There is also a notion of continuous dimension in a finite von Neumann algebra. A projection of trace $a$ plays the role of a subspace occupying the fraction $a$ of the ambient space. Gao, Gribling and Li used this dimension to define a tracial Haemers bound. They asked whether the two bounds can be strictly separated \cite[Section 4.5]{ggl}. One obstacle in transferring results on operator algebras to this question is the freedom in the finite-dimensional fitting matrix. Its entries may be unbounded, and the maps describing its row and column spaces may have no adjoint relation.

In this paper we give a separation. In fact we can hold the independence number and several stronger upper bounds fixed while asking whether strict separation occurs. The resulting decision problem has the complexity of deciding that a given program fails to halt on at least one input. We first describe the statements and their different dependencies.

\subsection{The graph parameters}

All graphs are finite, simple and nonempty. For a graph $G$ put $J=\overline G$. Write
\[
 T(G)=\mathcal H_{\tr}(G),\qquad
 H(G)=\mathcal H_f(G;\C),\qquad
 P(G)=\xi_f(J).
\]
The three quantities are respectively tracial Haemers, complex fractional Haemers and complex projective rank of the complement. We recall their full definitions in Section~\ref{conventions}. In particular $P$ uses \emph{orthogonal} projections. We denote fractional Haemers over a field $K$ by $H_K$. The comparison
\[
             \alpha(G)\le T(G)\le H(G)\le P(G)
\]
will be used throughout. Let $\Theta$ denote Shannon capacity, $\vartheta$ the Lov\'asz number, and $\chi_{\qc}$ the commuting quantum chromatic number.

\begin{theorem}[Separation]\label{separation}
There is a graph $G$ with
\begin{align*}
 \alpha(G)=\Theta(G)=\vartheta(G)
     &=T(G)=\chi_{\qc}(\overline G)=3,\\
 H_K(G)&>3\quad\text{for every field }K .
\end{align*}
The same graph works for all characteristics. The size of the strict gap may depend on the characteristic.
\end{theorem}

The positive-characteristic assertion comes from a separate algebraic condition imposed on the same graph. The proof for complex matrices can also be carried out without this extra condition. In particular, the inference from a failure of matrix approximation to a separation over $\C$ works for any finite system witnessing the failure.

\begin{corollary}\label{cayleycor}
The ratio $H(G)/\chi_{\qc}(\overline G)$ is unbounded on Cayley graphs of alternating groups. So is $H/T$. The same examples work over every field of characteristic zero. There are also examples with an unbounded ratio $H/T$ on which $T=\Theta=\alpha$.
\end{corollary}

One consequence is a failure of monotonicity. With the convention $G\le_{\qc}G'$ for a commuting homomorphism from $\overline G$ to $\overline{G'}$, the graph in Theorem~\ref{separation} satisfies
\[
              G\le_{\qc}\overline{K_3},\qquad H(G)>H(\overline{K_3}).
\]
This distinguishes the complex fractional bound from the commuting monotones studied in \cite{ggl}. For the asymptotic spectrum formulation of graph parameters see \cite{zuiddam}. No finite model of a commuting strategy is assumed.

\subsection{A criterion using ranks}

For a rectangular matrix $T$ over a finite factor with trace $\tau$, write $r_\tau(T)$ for the trace of its range projection, meaning the projection onto the closure of the range. We use \emph{unnormalized} matrix trace over the normalized trace on the factor. Thus $r_\tau(I_k)=k$. For a family of projections $p_1,\ldots,p_n$, the join profile is
\[
             S\longmapsto\tau\left(\bigvee_{i\in S}p_i\right)
                 \quad(S\subseteq [n]).
\]
Here $[n]=\{1,\ldots,n\}$ and the empty join is zero. Let $\mathcal C_n$ be the closed convex cone generated by all profiles $S\mapsto\dim_\C\sum_{i\in S}U_i$ of complex subspaces in a finite-dimensional space.

\begin{theorem}[Rank criterion]\label{criterion}
The following assertions are equivalent.
\begin{enumerate}
\item For every finite tuple $X$ in a type $\mathrm{II}_1$ factor with separable predual, every finite list $P_j$ of rectangular matrices of noncommutative polynomials over $\Q$, and every $\epsilon>0$, there are complex matrices $Y$ of some common order $m$ satisfying
\[
   \left|\rank P_j(Y)/m-r_\tau(P_j(X))\right|<\epsilon
                   \quad\text{for all }j.
\]
The approximating variables have no norm or adjoint constraints.
\item Every join profile of $n$ projections in any such factor belongs to $\mathcal C_n$, for every $n$.
\item $H(G)=T(G)$ for all graphs $G$.
\item If $\alpha(G)=\chi_{\qc}(\overline G)=d$, then $H(G)=d$.
\item If $\alpha(G)=\chi_{\qc}(\overline G)=3$, then $H(G)=3$.
\end{enumerate}
\end{theorem}

Moreover there is a simple form for a separating linear inequality in the event of failure. For a graph $B$, use the ordinary open neighborhood $N_B(i)$ and write
\[
 L_B(h)=\sum_{i\in V(B)}
       \big(h(N_B(i)\cup\{i\})-h(N_B(i))\big).
\]
We will construct a graph $B$, an integer $b$ and rational $\eta>0$ such that
\begin{equation}\label{linear}
                 L_B(h)\le (b-\eta)h(V(B))
\end{equation}
holds on the entire complex rank cone, while $L_B(h)=b$ and $h(V(B))=1$ for a tracial join profile. Thus equality of graph parameters tests a much broader approximation property than might be expected from the form of the objective.

\subsection{Thresholds and effectiveness}

The notation $\Pi^0_2$ refers to predicates expressible as $\forall n\,\exists t\,R(e,n,t)$ with $R$ decidable, and $\Sigma^0_2$ to their complements. Completeness is for computable many-one reductions on ordinary finite graph descriptions. Graph values are infima, so that equality at a rational number and attainment there are different questions.

\begin{theorem}[Equality and thresholds]\label{threshold}
The two decision problems $H=T$ and $P=T$ are both $\Pi^0_2$-complete. For every fixed rational $q>2$, so are
\[
                   H\le q,\quad H=q,\quad P\le q,\quad P=q .
\]
There is a common reduction for the four problems at each $q$. The graphs it produces have the following properties.
\begin{enumerate}
\item $T=q$, witnessed by projections of trace $1/q$ orthogonal on nonedges.
\item In the affirmative case $H=P=q$ but neither finite parameter has a witness at $q$. In the negative case $P\ge H>q$.
\item For every field $K$ of positive characteristic, $H_K>q$. In the affirmative case the infimum over these fields is $q$.
\item For $q=3$ one can impose
\[
        \alpha=\Theta=\vartheta=T=\chi_{\qc}(\overline G)=3 .
\]
\end{enumerate}
For rational thresholds at most two all four threshold tests are decidable.
\end{theorem}

Thus strict separation $T<H$ is $\Sigma^0_2$-complete. Even the promise that the five indicated invariants equal three leaves a $\Sigma^0_2$-hard problem. These conclusions concern the exact comparison. We claim no uniform numerical distinction between the two cases of the reduction.

\subsection{Inputs and proof organization}

Theorem~\ref{criterion} is a structural result. Its proof requires no existence theorem for groups without matrix approximations. In the main application two group-theoretic preprints supply such an input. Alekseev, Liu and Thom construct a countable non-hyperlinear group \cite[Corollary C]{alt}. Bachner associates to it a group which is not complex linear sofic \cite[Theorem 1.3]{bachner}. We use the statements of those results. In particular the separation is not an independent proof of the failure of Connes' embedding conjecture. The direction from a graph separation to such a failure was already studied in \cite[Theorem 4.29]{ggl}.

Theorem~\ref{threshold} uses a different preprint input. We use the finite multiplication tables of Grenfell \cite[Proposition 2]{grenfell}, including the signed permutation solutions in the completeness construction there. That theorem uses the linear game result of Fu, Yu, Zhang and Zhao \cite[Theorem 1]{fu}. We give the self-reference argument yielding a second obstruction from the same tables. Thus one may derive the graph separation by either route. The references share ideas about the geometry of approximate representations. Neither route requires an algorithm that takes a countable nonapproximable group and outputs its first finite obstruction.

The proof proceeds in three stages.
\begin{enumerate}
\item First replace simultaneous approximation of ranks by approximate solution of finitely many equations. Turn each equation into relations on partitions of the identity. In the forward direction these partitions consist of projections. In the reverse direction they need only be algebraic idempotents.
\item Next encode partitions by graphs. One construction gives a numerical estimate from a packing inequality. A second construction reduces the distinguished number to three, independently of the size of the system. The latter uses a three-color game related to the universality results of Harris \cite{harris,harrisapprox}. We give the algebraic argument over general rings.
\item Finally construct a single finite system that requires a sequence of finite tables to be solvable. Partitions produce graphs at the threshold three. An equality analysis for Kneser graphs transports the result to every rational threshold above two.
\end{enumerate}

Several distinctions enter the argument. Approximation in normalized rank allows arbitrary condition numbers. This is essential for the lower bound on fractional Haemers. Conversely, to approximate projective rank from above we make the auxiliary variables contractions. That step permits a uniform formula in self-adjoint involutions. The decoding of a matrix solution over an arbitrary field uses only algebraic identities.

\subsection{Relation with earlier rank constructions}

The use of normalized matrix ranks for groups and algebras goes back in particular to Arzhantseva and P\u{a}unescu \cite{ap}. The subspace constructions here draw on rank witnesses and sign encodings from \cite{li,ganzcone,ganzfield}. Li compares general Sylvester matrix ranks with ranks realized over regular rings \cite{li}. Our linear inequality compares a profile over a regular ring with profiles over a field. The conditional-rank expression in \eqref{linear} also occurs naturally in information theory, as in \cite{channel}. The argument below involves no coding theorem.

The layer construction and sign relations are adapted from \cite[Sections 8--11]{ganzfield}. We include their proofs, in particular the preservation of self-adjointness in the tracial direction and the distinction between individual projections and their approximating idempotents. The proof of the decision theorem builds on the counter and table techniques of \cite{grenfell}. The additional requirement is to enforce \emph{all} printed tables in a single system with bounded approximants. A choice between two complementary corners then fixes the tracial value independently of finite approximability.

\tableofcontents

\section{Graphs, projections and ranks}\label{conventions}

\subsection{Fitting matrices and complements}

We use $[n]=\{1,\ldots,n\}$. A nonedge of $G$ here always consists of two \emph{distinct} vertices. Thus an adjacency condition in $J$ has no diagonal exceptions to check. For a positive integer $t$ a $t$-fit of $G$ over a field $K$ is an array $M=(M_{ij})$ of $t$ by $t$ matrices over $K$ satisfying
\[
               M_{ii}=I_t,\qquad
          M_{ij}=0\quad\text{if }ij\in E(J).
\]
Both ordered blocks vanish. There is no symmetry requirement and one is free to use additional zeros. The infimum of $\rank(M)/t$ over all such arrays and all $t$ is $H_K(G)$. We work with this block convention throughout \cite{blasiak,bukh}.

The strong product $G_1\boxtimes G_2$ has pairs as vertices, with two distinct pairs adjacent when in each coordinate the entries are equal or adjacent. In particular a tensor product of fits, after reordering, is a fit of the strong product. The Shannon capacity is
\[
                 \Theta(G)=\sup_{k\ge1}\alpha(G^{\boxtimes k})^{1/k}.
\]
Restriction of a fit to an independent set gives an identity matrix. By taking tensor powers we obtain $\Theta(G)\le H_K(G)$, including over finite fields. For $P(G)$ we ask for rank-$t$ orthogonal projections in $M_D(\C)$, with orthogonal images on every edge of $J$, and take the infimum of $D/t$.

\subsection{Trace conventions}

Write $M$ for a von Neumann algebra with a normal tracial state $\tau$. For $A\in M_{a,b}(M)$ we view $A$ as a bounded map between the corresponding Hilbert space direct sums. In the polar decomposition $A=v|A|$, the projections $v^*v$ and $vv^*$ have equal traces for the matrix traces specified in the introduction. Indeed both traces are the sum of $\tau(v_{ij}^*v_{ij})$ over the entries. In particular the rank of $A$ plus the trace of its kernel projection is $b$. For a projection $p$ in a matrix amplification we refer to this trace as its dimension. The comparison of projections by dimension in a finite factor and the existence of subprojections of any smaller dimension in a type $\mathrm{II}_1$ factor are used in their usual sense \cite{mv}.

The implication from assertion 1 to assertion 2 of Theorem~\ref{criterion} involves only finitely many matrices, even though the cone permits arbitrary ambient dimension.

A complex subspace rank is $h(S)=\dim\sum_{i\in S} U_i$ for finitely
many subspaces in one finite-dimensional space. A join of projections
projects onto their closed linear span. Horizontal concatenations of
the projections have precisely these join ranks, so 1 implies 2.
The closure of the conic hull is also the closure of the positive
scalar multiples of single profiles. Approximate coefficients of
finite positive combinations by rationals and use direct sums.

To see the first implication explicitly, take the tuple of projections as $X$ and include the one-row matrix $[X_i]_{i\in S}$ for each nonempty $S$. For the approximating tuple $Y$ use $U_i=\im Y_i$. Even when $Y_i$ is far from an orthogonal projection in operator norm, this row matrix has rank $\dim\sum_{i\in S}U_i$. Division by $m$ gives a point of the cone. Simultaneous approximation, followed by closure, proves the assertion.

\subsection{From profiles to bounds}

Use the tracial representation of \cite[Definitions 4.2--4.3]{ggl}. With
$J=\overline G$, it consists of projections $p_i$ of trace $1/\lambda$
in a von Neumann algebra with normal tracial state such that
$p_i\wedge\bigvee_{j\in N_J(i)}p_j=0$ for every $i$. The infimum of
$\lambda$ is $\mathcal H_{\tr}$. In this paragraph we can assume the
algebra lies in a separable-predual type $\mathrm{II}_1$ factor.
Indeed pass to the support of the trace and the algebra generated by
the finitely many projections. These operations preserve the required
finite joins and meets. The tracial GNS space is separable by polynomial
density. Use a trace-preserving embedding into such a factor \cite[Theorem A]{cdi}.
This normal embedding preserves finite joins and meets. In finite
von Neumann algebras,
\[
\tau(p\vee q)-\tau(q)=\tau(p)-\tau(p\wedge q)
\]
by the polar decomposition of $(1-q)p$.

For clarity on the reduction to a factor, normality of a trace-preserving inclusion with faithful normal traces follows by taking increasing bounded nets of positive elements. The supremum of their images lies below the image of their supremum, and the difference has trace zero. Passing initially to the central support of the state is a normal unital map into the reduced algebra, where the unit is that support. Normality preserves the support projection of each finite sum of positive elements, hence also the joins and, by complementation, the meets used here. In forming a separable subalgebra the same joins and meets are obtained by spectral calculus. These reductions do not require the subalgebra generated by a finite set of projections to be a factor.

\begin{lemma}\label{fits}
Over any field, a $t$-fit of rank at most $D$ exists if and only if there are rank-$t$ idempotents on $K^D$ mutually annihilating in both orders on edges of $J$.
\end{lemma}

\begin{proof} Factor a
fitting matrix with identity diagonal blocks of size $t$ as blocks
$V_i U_j$ through its rank space, padding with zeros in dimension $D$ if needed. The map $E_i=U_iV_i$ is idempotent because $V_iU_i=I_t$. Its image is $\im U_i$ and edge products vanish. Conversely choose $U_i$ identifying $K^t$ with $\im E_i$ and $V_i=U_i^{-1}E_i$, using the inverse only on the image. Then $V_iU_i=I_t$ and $V_iU_j=V_iE_iE_jU_j$ vanishes on edges. The fit factors through $K^D$.
\end{proof}

Equivalently use dimension-$t$
subspaces disjoint from the sums of their neighbors in $J$, by choosing
kernels containing those sums. This proves
$\mathcal H_{\tr}\le\mathcal H_f(\cdot;\mathbb C)$ using ordinary
orthogonal projections onto these subspaces.

Assuming 2, approximate a tracial join profile by scaled complex
subspace ranks. In each approximant choose in $U_i$ a complement
to $U_i\cap\sum_{j\in N_J(i)}U_j$. Its scaled dimension tends to
$1/\lambda$ by the trace identity, and the scaled dimension of the
total span tends to at most one. Trim all the complements to the
minimum dimension. They remain disjoint from the respective neighbor
sums, proving $\mathcal H_f\le\lambda$. This gives 3.

In the trimming step, if the scaling coefficient is $c$ and the common remaining dimension is $t$, we have $ct\to1/\lambda$ because the number of vertices is fixed. In particular $t$ is eventually positive. Writing $D$ for the dimension of the whole span, the desired ratio satisfies
\[
                 \limsup \frac Dt
              =  \limsup \frac{cD}{ct}\le\lambda.
\]
No uniform lower bound on an angle between a subspace and its neighbor sum is involved.

\subsection{Colorings and the Lov\'asz bound}

A commuting $d$-coloring of $J$ means projections $p_{i,c}$ in a
tracial von Neumann algebra summing to one over $c$ for each $i$,
orthogonal within each row and with $p_{i,c}p_{j,c}=0$ on edges \cite{ggl,pss}.
Taking a direct sum over the colors with equal trace weights gives
trace-$1/d$ projections orthogonal on edges. Thus
$\alpha(G)\le\mathcal H_{\tr}(G)\le\chi_{\qc}(J)$, the lower bound
following by the trace identity on an independent set of $G$.
These orthogonal representations also give $\vartheta(G)\le d$.
Indeed in the tracial $L^2$ space the projections scaled by $\sqrt d$
give unit vectors orthogonal on nonedges of $G$ and having inner
product $1/\sqrt d$ with the identity. Use the orthonormal
representation formula \cite{lovasz}, realifying if necessary. Consequently
3 implies 4, which implies 5.

In this terminology a coloring uses a tracial algebra model for the synchronous coloring game \cite{cond,pss}. A finite-dimensional Hilbert space for the players is not required. To check the orthonormal representation argument directly, let $p_i$ be the projections after taking the direct sum. They have trace $1/d$ and $p_ip_j=0$ for $ij\in E(J)$. The unit vectors $\sqrt d\,p_i$ have real Gram matrix since $\tau(p_ip_j)=\tau(p_ip_jp_i)\ge0$. These vectors and the unit lie in a real subspace of finite dimension after realification and taking their span. In the handle formulation of $\vartheta$, every squared inner product with the handle is $1/d$, giving the stated upper bound \cite{lovasz}.

\begin{example}
For $G$ edgeless on $d$ vertices the fit is forced to be the identity, so $H_K(G)=d$. Equivalently $J$ is a clique. Its commuting coloring by $d$ colors can be taken scalar. In our separation a different graph will admit the same size clique in the complement and a commuting coloring with exactly that many colors. If the latter could be chosen in a finite-dimensional tracial algebra, the direct sum argument, or its restriction to a nonzero matrix summand with the ordinary normalized trace, would force $P(G)\le d$. Accordingly, the distinction between models persists even at the level of the coloring used to certify the small bound.
\end{example}

\section{Finite equations detecting an obstruction}\label{obstruction}

\subsection{Encoding a rank interval}

We prove the contrapositive to the remaining implications of Theorem~\ref{criterion}. The next lemma is the reason to test rectangular polynomial matrices. All auxiliary equations can be imposed entry by entry and involve a finite number of variables regardless of the ranks being approximated.

\begin{lemma}\label{equations}
If assertion 1 fails, there is a finite system of rational noncommutative polynomial equations admitting a solution by contractions in a separable-predual type $\mathrm{II}_1$ factor, but admitting no sequence of complex matrix assignments whose normalized residual ranks tend to zero. The latter statement allows arbitrary norms.
\end{lemma}
\begin{proof}

Write $\rho_m(A)=\operatorname{rank}(A)/m$ also for rectangular
matrices built out of $m$-square blocks. Suppose assertion 1 fails
for some $X,P_j,\epsilon$. There is a finite system of unstarred
polynomial equations with rational coefficients, satisfied by bounded
operators in the same factor, with \textbf{no} sequence of complex square
matrix solutions up to errors tending to zero in $\rho_m$. The orders
$m$ may vary arbitrarily.

Here are the rank witnesses proving this. For $T=P_j(X)$ with $n$
columns over the factor, choose rational $a/k\ge0$ strictly below
$r_\tau(T)$ and within $\epsilon/2$ of it, taking zero for rank zero.
A spectral cut of $|T|$ bounded away from zero still has trace at
least $a/k$ if $a>0$. By comparison of projections in matrix
amplifications of a finite factor we can put $a$ copies of the unit
inside $k$ copies of this cut. Polar decomposition and bounded
inversion on the cut give rectangular $L,R$ with
\[
L T^{\oplus k} R=I_a .
\]
For the upper estimate choose $c/l\ge0$ below the kernel dimension
$n-r_\tau(T)$ within $\epsilon/2$, again taking zero at zero.
The same comparison inside $l$ copies of the kernel gives $S,W$ with
$WS=I_c$ and $T^{\oplus l}S=0$. Omit vacuous equations. All
auxiliaries are new variables entry by entry. For rank-approximate
solutions the first set implies $k\rho_m(P_j(Y))\ge a-o(1)$.
The second implies that the image of $S$ has dimension at least
$(c-o(1))m$ and maps under $P_j(Y)^{\oplus l}$ to dimension $o(m)$,
so $l(n-\rho_m(P_j(Y)))\ge c-o(1)$. Here a block error has rank at
most the sum of its entry ranks. This contradicts failure of 1.

For example, the lower-rank witness uses a partial isometry $v$ with $v^*v=I_a$ and $vv^*$ under the indicated spectral projection of $|T|^{\oplus k}$. For $T^{\oplus k}=u|T^{\oplus k}|$ and its spectral cut $e$ we may use
\[
     R=v,\qquad L=v^*\big(|T^{\oplus k}|^{-1}e\big)u^* .
\]
The expression in parentheses is defined by bounded spectral calculus. The upper-rank witness is an isometry into the kernel with left inverse its adjoint. Only the displayed polynomial equations for these witnesses are imposed in the matrix approximants. A matrix residual with entries $A_{ij}$ has rank at most $\sum_{ij}\rank A_{ij}$, since it is a sum of inclusions of those blocks. All sizes are fixed before taking the approximation sequence.

There are finitely many entries in the exact solution. Replace each variable in the system by a sufficiently large positive integer multiple of a fresh variable. The new system has a solution by contractions. Any approximate solution still yields one of the original system by substitution. This proves the lemma.
\end{proof}

\begin{remark}
Using a spectral cut resolves a potential endpoint problem. A positive operator can have support one and fail to have a bounded inverse. Writing a left inverse for this operator on its entire support could exclude the intended exact model. We ask only for rational lower bounds strictly below a nonzero rank and use finiteness and normality of the trace as the cut moves toward zero. The upper estimates use actual kernels, which are closed. Thus the two directions do not demand the same spectral regularity.
\end{remark}

\subsection{From contractions to signs}

We now encode these equations by polynomials in signs, i.e. variables
squaring to one. In the exact tracial model the signs can be taken
self-adjoint. For a self-adjoint contraction $A$, the two matrices
\[
S_\pm(A)=
 \begin{pmatrix}
 A&\pm(1-A^2)^{1/2}\\
 \pm(1-A^2)^{1/2}&-A
 \end{pmatrix}
\]
are self-adjoint signs. Their average multiplied by
$\operatorname{diag}(1,-1)$ is $\operatorname{diag}(A,A)$. Any
bounded operator is an integer multiple of $A+iB$ for self-adjoint
contractions $A,B$. The scalar $iI_2$ is itself the product of the
three self-adjoint Pauli signs in the order $X,Y,Z$. Consequently
every doubled solution entry is a rational polynomial in signs.
Substitute those polynomials, clear denominators and adjoin the
reversal of each word-polynomial equation, which holds by taking
adjoints. Approximate algebraic solutions of this larger system would
still give approximate solutions of the old system by evaluation,
even without any adjoint condition on the matrices.

More precisely, write the Pauli signs as
\[
 X_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Y_0=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
 Z_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
For a contraction $T=A+iB$ with self-adjoint real and imaginary parts use the substitution
\[
 \tfrac12(S_+(A)+S_-(A)) Z_0+
 X_0Y_0Z_0\,\tfrac12(S_+(B)+S_-(B)) Z_0.
\]
Each named sign becomes an indeterminate. The equalities defining an actual Pauli triple are unnecessary. In the chosen lift $X_0Y_0Z_0=iI_2$, and in every decoding the formula still defines a value for the old variable. In particular no scalar square root of $-1$ is required for decoding over a different field. This asymmetry also explains why adjoining the reversed equations is harmless. The exact model supplies both equations, while decoding uses just the original order.

For a fixed finite system of polynomial equations an equivalent formulation of the obstruction is that for some $\epsilon_0>0$, at every positive order, at least one residual has normalized rank at least $\epsilon_0$. If this were false, choose assignments making the maximum residual rank less than $1/j$ at successive orders. We need no modulus for the order as a function of the error.

\section{Partitions and conflicts}\label{signs}

\subsection{The algebraic requirements}

\begin{proposition}\label{partition}
Given finitely many rational polynomial equations with a specified bound of one for the intended operator solutions, one can effectively produce a finite set of partitions and conflicts with the following properties.
\begin{enumerate}
\item From a solution by contractions in a tracial von Neumann algebra one obtains a solution by projections in a matrix amplification.
\item From any solution by idempotents in a unital complex algebra one recovers values satisfying the original equations in that algebra.
\item The lifts in the first assertion work in a rank quotient of matrix sequences equipped with adjoint, provided the equations have representatives of norm at most one with residuals of vanishing normalized rank.
\end{enumerate}
For integral equations the recovery works as well over any algebra in which two is a unit, with coefficients mapped into the algebra.
\end{proposition}

Here a rank quotient can be taken using ordinary limits or limits along a free ultrafilter. A sequence represents zero if its normalized rank tends to zero in that sense. This is a two-sided ideal stable under adjoints. Full dimension properties needed later are established in Section~\ref{limits}. For the third assertion it suffices to do the initial lift to signs separately in each matrix algebra. The resulting signs solve the sign equations in the quotient since the polynomial substitution gives the doubled variables exactly in each coordinate, and reversal preserves rank of the errors. All further lifts are algebraic operations on those signs after finite amplifications. In particular no continuous functional calculus for an abstract rank quotient is used.

\subsection{Joint outcomes}

We record the details of the sign construction of \cite[Sections 9--10]{ganzfield},
which uses the doubling trick of Slofstra \cite[Section 4]{slofstra}. A partition is
a finite labelled list of pairwise annihilating idempotents summing
to one. Conflicts impose mutual annihilation. Use distinct occurrences
even for repeated events. Copies of a binary event can be identified
by conflicting each with the other's complement. All parts can
therefore be taken to have distinct vertices in disjoint lists.
A sign corresponds to a binary partition via $s=2p-1$.

A commuting list of signs with specified allowed joint outcomes
is imposed by a partition of the outcomes, conflicting each part
with every inconsistent binary part. Multiplication by the two
partition sums shows that each binary part is the corresponding
sum of joint parts, and conversely one uses products. This also
imposes commuting products of signs and can specify constants.
Only nonempty outcome lists are needed.

For example, let $e_t$ denote the part for a joint outcome $t$ and let $p_i$ be the positive part of a sign. If $t_i=-1$, the conflict says that $p_i e_t=e_t p_i=0$. If $t_i=1$, it says that $(1-p_i)e_t=e_t(1-p_i)=0$. Multiplying by $\sum_t e_t=1$ gives
\[
                         p_i=\sum_{t:t_i=1}e_t .
\]
So all these $p_i$ commute. In the reverse direction, given commuting binary partitions whose forbidden products vanish, the joint products are a partition. This also shows how to introduce a new sign for the negative of a prescribed sign, by exchanging its two parts, or to impose that a sign be constant by allowing a single outcome.

\subsection{Averaging a polynomial}

First allow extra relations $iji=k'$ between signs. Pad each
integer equation, after doubling all coefficients, by cancelling
pairs to a common power of two $p=2^a$ of signed words. Use the
identity to make the lengths the same within each equation.
Introduce sign pairs $(Z_j,F_j)$, $1\le j\le a$, commuting across
pairs and with the original signs, and require $F_j Z_j F_j=-Z_j$.
Let $E_s$ denote the joint $Z$ parts and $Q$ the all-positive $F$
part. The flips act transitively on the sectors and fix $Q$ on
both sides, so $QE_sQ=Q/p$. Also $E_sQE_s=E_s/p$, by expanding
$Q$ as the average of products of flips.

For the first identity, $QE_sQ$ is independent of $s$ by the flips, and the sum over $s$ equals $Q$. For the second, in the expansion
\[
               Q=2^{-a}\sum_{S\subseteq[a]}\prod_{j\in S}F_j
\]
only the empty product fixes a sector. In particular $Q$ cannot be zero in any nonzero model. Requiring these relations is algebraic, even if the model is not a Hilbert space. Padding is possible because the number of words after doubling is even, and each added pair $w,-w$ increases it by two. One may take $p\ge2$ and use identity letters even for constant terms. The same sector signs can be used for all equations.

At each letter position use a sign commuting with the $Z$ signs,
agreeing in each sector with the prescribed signed letter for that
sector. To impose agreement, conflict the parts of its joint
partition with the sector signs against the inconsistent original
letter parts. Both signs preserve the sector and the inconsistent
products vanish in both orders, proving agreement there. Their
ordered product is $W=\sum_s E_s w_s$ with $w_s$ the signed
words. By successive conjugacies form the sign $W(2Q-1)W^{-1}$
and conflict its positive part with $Q$. This gives
$QWQ=QW^{-1}Q=0$. Since all words commute with $Q$, the first
identity gives $(\sum_s w_s)Q=0$. Sandwiching by $E_t$ and summing
over $t$ gives the equation. The second gives its reversal.
Conversely take the $p$-fold diagonal amplification, the usual
sector signs and bit flips, and blockwise signed letters. Both
compressions vanish. The temporary signs remain self-adjoint in
the tracial model because the conjugating signs are unitary.

To spell out the compression, put $R=WQW^{-1}$. We impose both $QR=0$ and $RQ=0$. Multiplying by $W$ on the right and $W^{-1}$ on the left respectively gives the two compressions. In the first we have
\[
             0=QWQ=p^{-1}\left(\sum_s w_s\right)Q .
\]
The word sum commutes with each $E_t$. Compression by $E_t$ therefore yields $(\sum_s w_s)E_t=0$ for every $t$. Only units obtained from powers of two have been cancelled. The same proof uses the inverse words for the other compression. Since the letters are involutions, inverting a signed word simply reverses it with the same scalar sign. The sign $W(2Q-1)W^{-1}$ is obtained by conjugating with the last letter first. This ordering avoids an unintended reversal of the word selected by a sector.

\subsection{Removing conjugation relations}

For clarity, to eliminate the conjugacies, introduce a shared
sign $f$ and impose
\[
x=y_xz_x=fw_x,\qquad [y_x,z_{x'}]=0,\qquad f y_x f=z_x
\]
for each old sign, where the products defining $x$ are commuting
and brackets mean the commutator vanishes. Replace each $aba=c$
by $w_a y_b w_a=z_c$. Conjugating this last equation by $f$ and
multiplying gives $w_a b w_a=c$, and $f$ commutes with every old
sign, so $aba=c$. Using block diagonal notation $D(u,v)$ and
$J(u,v)=\left(\begin{smallmatrix}0&u\\v&0\end{smallmatrix}\right)$,
an extension after doubling is
\[
y_x=D(x,I),\qquad z_x=D(I,x),\qquad f=J(I,I),\qquad w_x=J(x,x).
\]
Here the new conjugating sign $w_a$ commutes with $f$. Multiplying $w_a y_b w_a=z_c$ by its conjugate under $f$ gives $w_a y_bz_b w_a=z_c y_c$. Also $w_a=fa$ and $f$ commutes with $b$, so the left side is $aba$. The relations involving old signs, including any already imposed by joint outcomes, are retained. In the lift each old sign is now $\diag(x,x)$ and each old partition is doubled diagonally. The shared $f$ exchanges the two diagonal coordinates, and $J(a,a)D(b,I)J(a,a)=D(I,aba)$.

All remaining conjugacies $iji=k'$ have $j$ commuting with $k'$.
Replace each by six commuting triples of product one,
\[
\begin{gathered}(i,u_1,u_2),\quad (j,u_2,u_3),\quad (u_3,u_4,u_5),\\
 (i,u_5,u_6),\quad (k',u_6,u_7),\quad (u_1,u_4,u_7).\end{gathered}
\]
They give $iji=u_1u_2u_2u_3u_5u_6=u_1u_4u_6=u_7u_6=k'$.
After another diagonal doubling take the seven new signs in order to be
\[
\begin{gathered}
 J(i,i),\quad J(I,I),\quad J(j,j),\quad J(ji,ij),\\
 D(jij,i),\quad D(jk',I),\quad D(j,k').
 \end{gathered}
\]
Each is an involution and the first two entries of each triple
multiply to the third, using $iji=k'$ and $jk'=k'j$. Each is
self-adjoint for self-adjoint inputs. This finishes the construction.
All implications from partition relations back to the original
equations hold in any unital rational algebra.

For the six triples the third product, for instance, is
\[
                  J(j,j)J(ji,ij)=D(jij,i).
\]
The fourth gives $D(ijij,1)=D(k'j,1)$, and the last gives $D(j,iji)$. Since each factor and product squares to one, commutation within the triples follows. The off-diagonal blocks $ji$ and $ij$ are adjoints for self-adjoint inputs. The same diagonal doubling of the old variables suffices for all occurrences, with a separate set of seven fresh signs for each relation. This completes Proposition~\ref{partition}.

\subsection{A gap at a partition system}

Apply the construction to the system of Lemma~\ref{equations}, still under the hypothesis that assertion 1 fails.

Let $B$ be the conflict graph including all within-list edges, with
$n$ vertices in $b$ nonempty partition lists. It has an exact
projection solution in a finite factor, with the parts in each list
summing to identity. But for complex idempotents $E_i$ of common
order $m$ mutually annihilating on edges, there is a rational
$\eta>0$ independent of $m$ such that
\[
\sum_i \rho_m(E_i)\le b-\eta.                                  \tag{P}\label{packing}
\]
Indeed the sum in each list is an idempotent of rank equal to the
sum of the constituent ranks. If total normalized rank approached
$b$, the missing part of every list would have normalized rank
tending to zero. In the product algebra of the matrix sequence
modulo the two-sided ideal of sequences of vanishing normalized
rank, the partitions would be exact. The algebraic implications
above would yield a solution of the polynomial system in that
quotient, whose representatives would contradict Section~\ref{obstruction}.

\section{From a rank inequality to a graph}\label{layer}

To get \eqref{linear}, take any family $U_i$ of complex subspaces in their
total span and choose a complement $W_i$ in $U_i$ to its intersection
with the sum of its neighbors. Project onto $W_i$ along a kernel
containing all the neighbors. The resulting idempotents satisfy
\eqref{packing} and their ranks are the summands of \eqref{linear}. The case of zero total
span is trivial. On the tracial solution, each projection is
orthogonal to the join of all its neighbors, so the left side is
$b$. To view this example in the terminology of \cite{li}, pass from
the finite factor $M$ to its ring of affiliated operators
$\mathcal U(M)$. This ring is von Neumann regular and carries the
faithful matrix rank given by range trace \cite{thom}. The rank of the
horizontal concatenation of the projections is their join trace.
In particular the example uses idempotents and has characteristic
zero.

There is a converse to the use of subspaces in this argument. For any family of idempotents satisfying the edge relations, put $U_i=\im E_i$. Their intersections with the respective neighbor sums are zero, since $E_i$ acts as identity on its own image and vanishes on that sum. Thus optimizing $L_B(h)$ for subspaces in an ambient space of given dimension is exactly the problem of packing idempotents with these edge relations and maximizing their total rank. One may first restrict to the span of the images, which is invariant under every $E_i$.

The gap persists after rescaling, finite conic combinations and passage to the closure by continuity. For the unscaled tracial example each list sums to one, so the full join is one. For each $i$ the neighbors all project into the orthocomplement of its range. This proves the assertion about \eqref{linear}, with precisely the normalization of the introduction.

\subsection{The layers}

Now use the layer graph \cite[Theorem 8.2]{ganzfield}. Form $J$ with $n$ mutually
adjacent anchors $a_l$ and $n$ layers of $B$ with vertices $(i,l)$.
The vertex $(i,l)$ is adjacent to every anchor except $a_l$.
Between different layers two vertices are adjacent exactly when
their first indices differ. Put
\[
G=\overline J,\qquad d=2n-b .
\]
Assign a distinct layer to each partition list. In its assigned
layer take all positions indexed by that list, and add the anchors
of the remaining layers. This is a clique of size $d$ in $J$.

Here the exact projection solution gives more than a tracial
subspace representation. It gives a commuting $d$-coloring of $J$.
Give each anchor a deterministic color $l$. Give each list $C$
its own $|C|-1$ reserved colors, all distinct from the anchor colors.
For each $j\in C$ fix a bijection from $C\setminus\{j\}$ to these
reserved colors. On the outcome $j$ of the projection partition
of $C$, color $(i,l)$ for $i\in C$ by $l$ if $i=j$, and otherwise
by the reserved color assigned to $i$ by that bijection. For each
position the projection of a color is the sum of its outcomes.
Within a list distinct first indices cannot receive the same
reserved color on the same outcome. Anchor colors shared by
different lists can coincide at two positions only in the same
layer, where adjacency gives orthogonal outcome projections by
the conflicts. The anchor edges also have no collisions. No
commutativity across different lists is needed.

For an explicit check of the number of colors, the reserved color sets have total size $\sum_C(|C|-1)=n-b$. There are $n$ anchor colors, yielding $d=2n-b$. In a list of length one no reserved color is needed. A single row of the coloring consists of sums of pairwise orthogonal outcomes and zero entries, hence is a partition of unity. For positions of a fixed list, a common reserved color would require the same first index on each outcome. Positions of that index in distinct layers are nonadjacent. Finally the clique count is $\sum_C |C|+(n-b)=d$ because different lists occupy different layers and have disjoint sets of indices.

\subsection{Dimension lost in restricting a fit}

We prove the lower bound $\mathcal H_f(G;\mathbb C)\ge d+\eta$
to include the uniformity as block size varies. Take an idempotent
representation with common rank $t$. The anchors split the ambient
space as their images $A_l$ and a common kernel $F$ of dimension
$f$, so the dimension is $nt+f$. Each position idempotent factors
as $U_{il}V_{il}$ with $V_{il}U_{il}=I_t$, using only $A_l$ and
$F$. Form the block pairing matrix through $F$ alone,
\[
M_{il,jk}=V_{il}|_F\,\pi_F U_{jk}.
\]
It has rank at most $f$ and is zero whenever $i\ne j$ and $l\ne k$,
by the cross-layer conflicts.

We recall the elimination argument \cite[Lemma 8.3]{ganzfield}. Restrict the
input blocks and the row-test blocks to kill $M$ at total
codimension at most $nf$. While its row space contains a nonzero
functional supported on a single first index $j$, restrict each of
the $n$ input blocks $(j,k)$ to the kernel of that component.
The rank drops by at least one and the cost is at most $n$.
At remaining rank $r$, deletion of any fixed first index $i$
is injective on the row space. After that deletion the row groups
$(i,l)$ have disjoint supports for different $l$. Their individual
ranks therefore sum to at most $r$. Summing over $i$ shows that
all remaining pairings can be killed by restricting row tests at
cost at most $nr$. This proves the cost bound.

To justify the row-space argument with rectangular blocks, write the input space as $\bigoplus_{j,k}D_{jk}$ and its dual accordingly. After the first stage the $D_{jk}$ may have unequal dimensions. If another supported row functional exists, intersecting the individual input spaces with the kernels of its components kills that nonzero linear combination of rows. Hence the row rank drops. At termination let $R_{il}$ be the span of the rows with the indicated two indices. For fixed $i$, restrict each $R_{il}$ to the input spaces of first indices $j\ne i$. This operation is injective on their sum. Its images lie in disjoint groups of dual coordinates, because for $j\ne i$ the only allowed $k$ is $l$. Thus
\[
                    \sum_l \dim R_{il}\le r .
\]
Passing to the kernel of each block row map on the row-test space now kills the entire pairing. The cost is $n(f-r)+nr$ or less.

The use of two independent restrictions is important. The input space and row-test space at a vertex pair nondegenerately before restriction. On subspaces of codimensions $s,t'$ the rank of the restricted pairing is at least $t-s-t'$, since restricting each side loses at most the corresponding codimension. By choosing a nonsingular minor and changing bases on one side we may arrange an identity pairing of that rank.

In some layer the combined losses of its inputs and row tests
sum to at most $f$. At each of its positions the original identity
pairing, now restricted, has rank at least $t$ minus the losses
at that position. The pairing now factors entirely through its
anchor. Choose dual subpairs of full retained rank there, giving
idempotents inside the $t$-dimensional anchor image. All required
cross pairings in that layer are still zero since the original
pairings and the contributions through $F$ vanish on conflicts.
Thus \eqref{packing} gives
\[
nt-f\le (b-\eta)t,\qquad (nt+f)/t\ge 2n-b+\eta .
\]
Since $J$ has a clique of size $d$ and a commuting $d$-coloring, this contradicts assertion 4. The strengthening to assertion 5 is proved in Section~\ref{colour}. Applying
the bounds in Section~\ref{conventions} and $\alpha\le\Theta\le\vartheta$ \cite{lovasz} gives
the claimed equalities whenever 1 fails. The model also witnesses
$G\le_{\qc}\overline{K_d}$, since this is the existence of a
commuting homomorphism $J\to K_d$. The target has fractional
Haemers bound $d$.

\section{Failure of matrix approximation}\label{group}

\subsection{The group-theoretic input}

A countable group is complex linear sofic if it embeds into a metric ultraproduct of groups $\mathrm{GL}_{n_j}(\C)$ for the distances
\[
                  d_j(A,B)=\rank(A-B)/n_j.
\]
See \cite{ap,bachner}. Left and right multiplication by an invertible matrix preserve this metric. A sequence of maps from a countable group defines an embedding of the required kind if, for each fixed pair, the multiplication errors tend to zero and distinct elements have images at positive limiting distance along the ultrafilter. Amplification by identities allows the orders to tend to infinity. The group obstruction used below is for this rank metric, including matrices of arbitrarily large operator norm.

A group is hyperlinear when it embeds in a metric ultraproduct of finite-dimensional unitary groups with normalized Hilbert--Schmidt distance. In \cite[Corollary C]{alt} the non-hyperlinear group is an amalgamated double of a Kazhdan group over an infranormal nonnormal Kazhdan subgroup. The concrete pair given after the proof there consists of countable groups, hence so does the double. We only need this existence conclusion. The second step changes the group before applying a rank metric.

By \cite[Corollary C and the example after its proof]{alt} choose a countable
non-hyperlinear group $H$. By \cite[Theorem 1.3]{bachner} the countable group
\[
\Gamma=\operatorname{EL}_3(\mathbb F_{11}[H])
\]
is not complex linear sofic. The finite field here is used to define
a discrete group. All matrix approximations in what follows are over
$\mathbb C$.

Suppose assertion 1 holds. Take the left regular unitaries $u_g$
in the group von Neumann algebra of $\Gamma$, with its canonical
trace, and embed this tracial algebra in a separable-predual
type $\mathrm{II}_1$ factor \cite[Theorem A]{cdi}. For $g\ne h$ the rank of
$u_g-u_h$ is at least $1/2$. Indeed the kernel corresponds to the
invariants of $u_{g^{-1}h}$, whose projection is zero in infinite
order and has trace $1/s$ in finite order $s\ge2$ by cyclic averaging.

Exhaust the group by finite inverse-closed sets containing the
identity. At stage $j$ approximate the ranks of the finitely many
polynomials
\[
X_1-I,\qquad X_g X_h-X_{gh},\qquad X_g-X_h
\]
with indices in the set to within $1/j$. A matrix assigned to $g$
has normalized nullity at most $2/j$ by the inverse relation.
Replace it by an invertible matrix at rank distance at most $2/j$
by completing its action on its kernel. Set the identity to $I$
and use $I$ outside the finite set. Every fixed multiplication
error tends to zero by subadditivity of rank distance under
products, and distinct elements remain separated in normalized
rank by at least $1/2-o(1)$. This gives an injective homomorphism
into a metric ultraproduct of complex general linear groups in
normalized rank, contradicting \cite[Section 2]{bachner}. Thus 1 fails.

\section{Amplification and field uniformity}\label{power}

\subsection{Changing the coefficient field}

In any characteristic-zero field a finite fitting matrix and its
rank are defined over a finitely generated subfield of that field,
which embeds in $\mathbb C$ by choosing a transcendence basis and
extending over the finite algebraic part. This proves the same
lower bound in every such field. The same argument, using bases
of the subspaces, applies to \eqref{linear}.

In fact $H_K=H$ for every field $K$ of characteristic zero. For the reverse bound start with a complex $t$-fit of rank $r$. Include its factorization through $\C^r$ in a finite system of polynomial equations over $\Q$ for the factors, imposing identity blocks and zeros as specified. By the weak Nullstellensatz the same system has a solution over $\overline{\Q}$, since the ideal remains proper over $\C$. The entries lie in a number field of some degree $e$. Replacing them by their multiplication matrices in a single rational basis gives an $et$-fit over $\Q$ factoring through dimension $er$. Extending scalars to $K$ proves the result after taking the infimum. The same reasoning preserves exact attainment at a fixed ratio when it is the infimum.

\subsection{Strong powers}

Fix the graph $G$ of Section~\ref{layer}, with common value $d$ and gap at least $\eta$. For the $k$-th strong power take a Cartesian product of independent
sets and tensor the coloring projections, using color tuples.
Distinct nonadjacent tuples in the strong power have a nonadjacent
distinct coordinate, so this is a commuting coloring of the
complement with $d^k$ colors. Thus all five parameters in the equality of Theorem~\ref{separation} equal $d^k$.

We recall the product argument of \cite{bukh}. A block-size-$t$ fitting matrix of
$G_1\boxtimes G_2$, grouped by its first coordinate, has diagonal
groups of rank at least $t\mathcal H_f(G_2)$ and zero groups on
distinct nonedges of $G_1$. Choose row and column maps in each
diagonal group reducing it to an identity of order
$\lceil t\mathcal H_f(G_2)\rceil$. The resulting fitting matrix
of $G_1$ has no greater rank. This gives supermultiplicativity,
and tensor products give the reverse inequality. Hence the ratio
in the separation is at least $(1+\eta/d)^k$ on these powers.

\section{Unbounded ratios on Cayley graphs of alternating groups}\label{cayley}

One can impose substantial symmetry. For every sufficiently large $k$ there is a Cayley graph $C_k$ on the alternating group $A_k$ with
\[
\frac{\mathcal H_f(C_k;\mathbb F)}{\chi_{\qc}(\overline{C_k})}
 \ \ge\ \frac{(1+\eta/d)^k}{(k+1)^{|V(G)|}}
\]
simultaneously for every field $\mathbb F$ of characteristic zero. The same lower bound holds with tracial Haemers in the denominator. Neither conclusion needs an equality of the five parameters for the symmetric graphs.

Partition the words in $V(G)^k$ according to their letter counts. There are at most $(k+1)^{|V(G)|}$ types. For a partition of the vertices of a graph, its fractional Haemers bound is at most the sum of the bounds of the induced parts. Indeed, take near-optimal fitting matrices, repeat blocks by tensoring with identities to obtain a common block size, and put the resulting matrices on the diagonal with zero cross blocks. Thus some induced type graph $U$ in the strong power has complex fractional Haemers bound at least $(d+\eta)^k/(k+1)^{|V(G)|}$. Its complement inherits the commuting coloring with $d^k$ colors. These bounds already give vertex-transitive examples on at most $|V(G)|^k$ vertices, since all coordinate permutations preserve the strong power and act transitively within the type.

For $k>|V(G)|$ each word has a repeated letter. The coordinate action of $A_k$ on the type is transitive since any odd permutation taking one word to another can be corrected by a transposition fixing the source. Fix one word $x$ of this type and use the surjection $\pi(a)=ax$ from $A_k$. Join distinct $a,b$ when their images are equal or adjacent in $U$. Left translation preserves adjacency, giving a simple undirected Cayley graph. Representatives of the fibers induce $U$, so restriction gives the required lower bound on the numerator, using Section~\ref{power} for the field extension. Pull back the complement coloring along $\pi$ to bound the denominator. In fact the two parameters are individually preserved by this passage. A fitting matrix pulls back by duplicating the rows and columns indexed by each vertex, and a coloring restricts to representatives. This proves Corollary~\ref{cayleycor}.

\section{Rank limits and multiplication tables}\label{limits}

\subsection{Ranks and corners}

A finite rational polynomial system in noncommuting variables has rank approximations when positive-order complex square matrices can make all residual ranks divided by the common order tend to zero. Equivalently there is an exact unital solution in some algebra
\[
A=\prod_i M_{n_i}(\mathbb C)\ \big/\ \{X \mid \lim_\omega \operatorname{rank}(X_i)/n_i=0\},
\]
with a free ultrafilter $\omega$. Indeed the displayed denominator is a two-sided ideal, and one may choose successively coordinates with arbitrarily small errors for a fixed finite list. Adjoint acts on $A$.

Here are details of the dimension conventions we use, in the regular ring setting also discussed by Li \cite{li}. A rectangular matrix over $A$ has rank given by the same normalized ultralimit using $n_i$ as denominator throughout. The rank is faithful, block additive, subadditive and nonincreasing under multiplication on either side. Every rectangular $X$ admits $Y$ with $XYX=X$ by choosing coordinatewise generalized inverses. Thus images and kernels on finite free right modules are direct summands, given by $XY$ and $I-YX$. We measure a summand by the rank of its defining idempotent. Isomorphic summands have the same dimension by extending both inverse maps by zero and applying the product inequality. Direct sums add by the same argument. Finite sums and intersections are images and kernels of block maps, and every inclusion of summands splits by restricting a projection. In particular dimension satisfies the modular law, and equality of dimensions in an inclusion implies equality. A nonzero idempotent corner is again such a limit, now with its own normalized ranks. Indeed one can correct a representative $E$ to an idempotent on each coordinate by keeping its action on $\ker(E^2-E)$ and extending by zero on a complement. This changes it by negligible rank. In bases adapted to the image and kernel the corner is a full matrix block, of positive limiting relative size. Zero-size terms outside an ultrafilter-large set can be discarded. These arguments apply to finite amplifications too. The purely algebraic rank arguments, without adjoint, work over any one field in place of the complex field.

For use with corners, here are two further details. If $E^2=E$ in the quotient and $e_j$ is a representative before correction, then $\ker(e_j^2-e_j)$ is invariant under $e_j$ because the defect commutes with $e_j$. The corrected idempotent therefore agrees with $e_j$ on a subspace of codimension $o_\omega(n_j)$, where $o_\omega(n_j)/n_j$ tends to zero along the ultrafilter. Writing $m_j$ for its ordinary rank, its compressed matrix algebra has denominator $m_j$ when its own unit is normalized. Since $\lim_\omega m_j/n_j>0$ for a nonzero corner, the negligible sequences in the two normalizations agree there. Conversely, an arbitrary matrix in the smaller algebra lifts by zero extension. Thus the corner identification is onto. When $E$ is algebraic this identification need not respect adjoint, and we use it only to decode algebraic relations.

For transposes over a fixed field, transpose at each coordinate induces an anti-automorphism of the quotient, preserving rank. The equality of the images of two idempotents $p,q$ is equivalent to
\[
                         pq=q,\qquad qp=p.
\]
If the transposed images are also equal, transposing those two further identities gives $qp=q$ and $pq=p$. This proves $p=q$. We will apply this argument to a Kneser representation, where a dimension calculation initially controls only the images.

\subsection{A table for one input}

Write $K$ for the halting set. From an input $i$ the table of \cite{grenfell} gives finitely many requirements $W_aW_b=W_c$ on invertible matrices with $W_0=I$, $W_1=-I$. If $i\in K$ there are exact solutions by signed permutations. This follows from the finite regular representation and the diagonal sign in \cite[Section 2.1]{grenfell}, including inverse and prefix labels. Otherwise every finite assignment respecting the prescriptions has a residual of normalized rank greater than $10^{-36}$. Consequently solvability in any $A$ implies $i\in K$. An invertible element has representatives of negligible normalized nullity, by its inverse relations. Completing the kernel to a bijection and fixing the two prescribed labels costs negligible rank.

We specify which features belong to the cited input. Proposition 2 of \cite{grenfell} gives a computable map to tables, a fixed gap for nonhalting inputs, and invertible solutions in the halting case. The fact that the positive solutions can be chosen unitary follows from the construction in Section 2.1 there, as follows. For the binary equations from \cite{fu}, a finite operator solution gives an involution representation with distinguished central involution acting by $-I$. There is a finite group in which the involution remains nontrivial. Indeed take the finitely many matrix equations, including inverse witnesses, use the weak Nullstellensatz to get number field entries and reduce modulo a prime of odd residue characteristic avoiding the denominators. The relation $j=-I$ survives. For this step it is irrelevant whether adjoints survive.

The table uses elementary matrices over the group algebra over $\mathbb F_{16}$ and then the regular action of a finite group of invertible matrices. Permutation matrices implement all its group operations. For the additional anticommutation relation, left multiplication by a nonidentity involution is a disjoint union of transpositions. The diagonal with entries $1,-1$ on each of those pairs anticommutes with the permutation. Products, inverses and partial products in a word representation remain signed permutations. This is the boundedness used below. The soundness assertion is used as an input for \emph{arbitrary} invertible complex matrices. Applying only a statement about unitary assignments would leave the idempotent argument incomplete.

The existence of the reduction uses a fixed admissible repetition count in the preprint input. We do not give a numerical count. After the count is fixed, all table production is effective, and the exponent in the complexity classification is independent of the count.

\subsection{A second finite obstruction}

\textbf{A special table.} There exists a fixed input $i_*$ whose table has no rank approximations but has a unitary solution in a finite factor with tracial state. To see this, let $D_i$ be the finitely presented group of the binary linear system in \cite[Section 2.1]{grenfell}, with generator involutions, a central sign involution $j$, commutations inside each equation and the indicated products $j^b$. Its presentation is computable from $i$. By the recursion theorem \cite{soare} choose $i_*$ which halts exactly if $j=1$ in $D_{i_*}$, by enumerating products of conjugates of relators and their inverses. Halting would give a positive-dimensional solution with sign $-I$ by completeness in \cite{fu}, which is impossible if $j=1$. Hence $i_*\notin K$ and $j\ne1$.

Use $D=D_{i_*}$ in place of the finite quotient in \cite[Section 2.1]{grenfell}. The free group on the letters maps to $D$, so all the elementary-matrix identities there descend to the countable group $\mathrm{GL}_3(\mathbb F_{16}[D])$. In particular the elementary word $w(g)w(-1)$ in equation (5) gives $\operatorname{diag}(g,g^{-1},1)=\operatorname{diag}(g,g,1)$ for a generator. These diagonals obey the linear-system group relations and the diagonal for $j$ is a nontrivial involution. Use left regular unitaries with the canonical group trace, passing to a finite factor by taking the group free product with a nonabelian free group, which has infinite conjugacy classes off the identity. The unitary $W$ for the diagonal of $j$ has trace zero. Its two eigenspace projections are equivalent since both have trace $1/2$ in a finite factor. A partial isometry between them plus its adjoint gives a self-adjoint involution $a$ with $aWaW=-I$. This realizes the four additional labels in equation (6) of \cite{grenfell}, and all inverse and prefix labels are unitary as required. No finiteness of $D$ is used here.

In more detail, the finite labels from the free group construction in \cite[Section 2.1]{grenfell} satisfy word identities already in the free group algebra. These include the identities from the triangular subgroup and its double cosets. They persist under the quotient to the group algebra of $D$. Even if two distinct labels now represent equal elements, there is no injectivity constraint on assignments. The binary equation relations imposed separately on the diagonal labels hold since the defining generators in $D$ are involutions and commute within each equation. The added four labels can be chosen as
\[
                      a,\quad aW,\quad aWa,\quad aWaW .
\]
The last equals $-I$, so the two fixed labels have their prescribed values. Here the canonical group trace is used before embedding in a factor. Equivalently use \cite[Theorem A]{cdi} for that embedding. Only equivalence of the two spectral projections in a finite factor is needed.

The logic of the obstruction is worth specifying. The equation $j=1$ in the presentation has an enumerable set of formal proofs. The machine obtained by self-reference halts upon seeing such a proof for its own presentation. Its halting would supply a representation taking $j$ to $-I$, excluding that proof. Consequently the machine does not halt and $j$ survives. This argument is of the kind used for the commuting-strategy example in \cite[Corollary 22]{fu}. It supplies one fixed finite system of equations with an exact unitary solution in a tracial algebra and no rank approximations over $\C$. The special system will occupy a complementary corner of the algebra used later.

\section{One bounded system requiring all tables}\label{counters}

Given a program $e$ we construct a finite rational polynomial system $\mathcal S_e$ such that

\begin{itemize}
\item solvability in any $A$ forces $e$ to halt on every nonnegative integer,
\item if $e$ is total, there are rank approximations in which every variable has operator norm at most one,
\item no positive finite order admits an exact solution.
\end{itemize}

The purpose of the eight variables is to make every finite portion of an unbounded computation visible on a module of positive dimension. The dimensions decay with the computation time. The construction uses exact relations in a quotient for the reverse implication. This permits a different positive dimension for every input and avoids a simultaneous estimate on approximation errors at infinitely many times.

\subsection{Geometric multiplicities}

Use eight commuting counters $C_j$, one for each of $x_i,y_i$ with $0\le i\le3$. The scalar for a counter value $a$ will be $2^{-a}$. Put
\[
\begin{gathered}(I-C_j)Z_j=Z_j(I-C_j)=0,\quad Z_j^2=Z_j,\\
 L_j(I-C_j)=I-Z_j,\qquad [Z_j,C_k]=0 .\end{gathered}
\]
For each $j$, omitting its index and writing $P=I-Z_j$, impose for $s,t=1,2$
\[
B_sD_t=\mathbf1_{s=t}P,\quad
 D_1B_1+D_2B_2=I,\quad D_s=D_s P,\quad B_s=PB_s,
\]
\[
C_jD_s=2D_sC_j,\qquad 2C_j B_s=B_s C_j .
\]
The maps commute with the other counters. Require the $Z_j$ to commute pairwise.

On the free right module of rank one over $A$, let $V_a$ denote the joint eigenspace with address $a\in\mathbb N_0^8$. For one counter $Z_j$ is identity on eigenvalue one by the equation for $L_j$, and zero on each other indicated eigenvalue. On the intersection $U$ of any already prescribed other eigenspaces, the row $(D_1,D_2)$ and column $(B_1,B_2)^t$ give mutually inverse maps between $(PU)^2$ and $U$. Hence $Z_jU$ has half the dimension of $U$. The same maps identify two copies at counter value $r+1$ with one copy at $r$, keeping all other prescribed values fixed. Consequently
\[
\dim V_a=2^{-8-\sum_j a_j}. \tag{C}\label{cell}
\]
This argument also works over a single matrix algebra with its normalized rank, proving impossibility in any fixed positive order since positive dimensions cannot be smaller than the reciprocal of that order. In finite approximations we use $L_j/2$ as the variable instead of $L_j$, replacing $L_j$ by twice that variable throughout.

Here is the eigenspace calculation in detail. Fix all previously prescribed values and work inside their intersection $U$. By the zero test the image of $Z_j$ is the kernel of $I-C_j$ on $U$. The row and column isomorphism gives
\[
               \dim U=2\dim PU,\qquad \dim Z_jU=\tfrac12\dim U .
\]
If $C_j$ has eigenvalue $2^{-r}$ on a vector then $B_s$ takes it to the eigenspace of $2^{-(r+1)}$. Acting in reverse, $D_s$ takes the latter space into the former. The column followed by the row is identity, and the row followed by the column is identity on two copies of the latter eigenspace because that space lies in $PU$. This proves the factor of two at each step. Nothing in this reasoning assumes diagonalizability of the eight operators in a putative solution, or asserts that every vector is a sum of joint eigenvectors. It suffices to work with one address at a time. Distinct addresses give independent submodules for each finite set of addresses, by interpolating the scalar eigenvalues in the commuting counters.

\subsection{Testing sums of coordinates}

For two disjoint nonempty sets of indices $I,J$ needed below, introduce $Q_{I,J}$ testing equality of the sums of their counter values. Write $Z_I=\prod_{i\in I} Z_i$ and $\beta_i=(1-Z_i)\prod_{k\in I,\ k<i}Z_k$ for $i\in I$, using a fixed order and the analogous expression for $j\in J$. Require
\[
Q_{I,J}=Z_I Z_J+
 \sum_{i\in I,j\in J} B_{i1} B_{j1}\, Q_{I,J}\, D_{j1}D_{i1}\,\beta_i\beta_j .
\]
On $V_a$ this is the desired scalar test by induction on the sum of the address. When both sums are positive exactly one term is selected. It lowers the two first positive counters, tests recursively, then restores the vector. When either sum is zero only the first term can contribute. A test for value one on counter $j$ is $B_{j1} Z_j D_{j1}$. No inversion of arbitrarily small nonzero differences is required.

The masks $Q_{I,J}$ are required only for the finitely many comparisons used below. At a fixed address the zero tests have scalar values zero or one, so the factor $\beta_i\beta_j$ selects precisely the first positive coordinate in each set if these exist. For a selected pair the operators $D_{j1}D_{i1}$ reduce the two positive coordinates. The intermediate vector may vanish, which causes no problem since
\[
 B_{i1}B_{j1}D_{j1}D_{i1}v=B_{i1}D_{i1}v=v
\]
on the selected address. The induction thus works without any commutation assumption between the lowering maps of different counters. This is useful because the formula uses just one branch per coordinate. All comparisons, including those testing $x_i=x_j$, use this same construction.

\subsection{Grids and the output condition}

The addresses at level $h$ are $x_i=u_i$, $y_i=h-u_i$ for $u=(t,a,b,c)\in[0,h]^4$ integral. Let $M$ be the product, in a fixed order, of the three equality tests comparing each spatial pair sum with the time pair sum. Use shifts $S_i^\pm$ with $s_i$ the address vector adding one at $x_i$ and subtracting one at $y_i$. Require
\[
C_j S_i^\pm=2^{\mp(s_i)_j} S_i^\pm C_j,\quad
 S_i^-S_i^+=I-Z_{y_i},\quad S_i^+S_i^-=I-Z_{x_i},
\]
\[
S_i^+Z_{y_i}=S_i^-Z_{x_i}=0,\qquad
 [S_i^\sigma,S_k^\nu]=0\quad(i\ne k).
\]
On each grid these are isomorphisms between neighbors with zero outward steps, identifying every space with the one at the origin by paths independent of the chosen coordinate order. A cell variable $Y$ satisfies $Y=MYM$ and commutes with all counters. It acts cellwise. Forward and backward reads are $S_i^-YS_i^+$ and $S_i^+YS_i^-$ respectively. Impose conditions at selected cells by left multiplication of the residual by $M$ and the corresponding tests, with complements for negations. We use only cases where the residual acts within each cell. These prescriptions are finite polynomial equations.

For instance, the mask for a level is one exactly on addresses satisfying
\[
        x_0+y_0=x_1+y_1=x_2+y_2=x_3+y_3 .
\]
At such an address a positive shift in direction $i$ moves to $x_i+1,y_i-1$ when $y_i>0$. Its inverse there is the negative shift at the new address. Whenever $x_i=0$ the negative shift from that cell is zero. Every cell is identified with the origin by applying positive shifts in increasing coordinate order. Interchanging two distinct adjacent shifts leaves the identification unchanged. Therefore transportation along any grid edge agrees with these identifications, also for inverse edges. In particular the two read expressions act in the original cell, returning zero when the requested neighbor is absent.

\subsection{A local description of the printed data}

As in \cite[Section 3.1]{grenfell}, let a deterministic program print on the spatial octant the successive tables for the inputs $(e,n)$, in order of $n$. Producing a table always terminates. On a data bit track write ones precisely at the triples $(a,b,c)$ of a table, mark one output tick at the origin, then erase before the next table. Wait until the tick exceeds every label. One tape on an axis suffices for the list, with a head walking along a marked path in the three positive coordinate directions to write a triple, retracing to consume unary directions from the tape and erasing the path on return. Each elementary head step is local. A finite alphabet records tracks and head state. The next symbol depends on the current and six adjacent symbols, with an exterior symbol for absent neighbors. Only the head writes, and a stationary step can read any wall information before moving. Starting from a head at the origin and blanks elsewhere, this gives the correct configuration at time $h$ on the spatial box $[0,h]^3$ even with exterior symbols beyond its far faces. Before that tick the head cannot have reached those faces, and other cells need no far-wall information to receive a move.

Take one cell variable per ordinary symbol. Prescribe the initial indicators on $Z_{x_0}$ by the spatial zero tests. Off $Z_{y_0}$ equate each forward time read to the sum, over neighborhoods yielding that symbol, of the ordered products of the seven indicators. For neighbors use the spatial reads with exterior indicator one minus the sum of ordinary reads. By induction the restrictions to each grid are precisely scalar indicators. Write $F$ for the sum for the data bit and $O$ for the output signal. Add a cell variable $U$ commuting with every spatial shift, required equal to $O$ on the spatial origin. Thus it copies the origin's output signal to every spatial site at that time.

To make precise the finite character of the update equations, let $\mathcal A$ be the ordinary alphabet and $\partial$ an extra symbol. For $\sigma\in\mathcal A$ let $Y_\sigma$ be its cell variable. At a cell the center indicator is $Y_\sigma$, the six neighbor indicators are the appropriate spatial reads and the missing-neighbor indicators are their complements after summing over $\mathcal A$. Denote the seven resulting functions by $R_d(\sigma)$, $0\le d\le6$, with $d=0$ for the center. Use the constant zero for its missing symbol. Let $\Phi$ be the total finite transition rule, defined arbitrarily on neighborhoods that do not occur. For each $\sigma$ impose
\[
\begin{split}
 M(I-Z_{y_0})\bigg(&S_0^-Y_\sigma S_0^+\\[-2pt]
   &-\sum_{\Phi(\sigma_0,\ldots,\sigma_6)=\sigma}
           R_0(\sigma_0)\cdots R_6(\sigma_6)\bigg)=0.
\end{split}
\]
The order is fixed. Every summand acts within each joint eigenspace. The initialization fixes exactly one indicator to the identity and the others to zero according to the starting configuration. On the induction hypothesis each neighborhood has a unique string of indicators giving a nonzero product, including the correct boundary indicators. Hence exactly the next symbol is forced.

The distinction between the far face of a finite grid and the unbounded tape causes no discrepancy through time $h$. Implement a transition by first having the head inspect its own symbol and adjacent walls, recording the intended direction in its state. In a second step a neighboring cell receives such a move by looking only at the direction on the sending head. A nonhead cell otherwise leaves its symbol alone. At time less than $h$ the head is away from the far faces, so tests for absence of a neighbor at those faces affect no inspection. The initial corner is recognized by the three spatial zero tests. This implementation uses extra ticks, which only increase the permitted output time.

\subsection{Forcing a whole table}

Use cell variables $G_i,H_i$ for $1\le i\le3$, commuting with shifts other than in their own direction, including time. Require $G_iH_i=H_iG_i=M$. Impose $G_i=G_j$ where $x_i=x_j$ and $G_i=I,-I$ where $x_i=0,1$ respectively. Finally impose
\[
Z_{y_0} M U F (G_1G_2-G_3)=0. \tag{O}\label{output}
\]
The uniform signal prevents partially printed tables from imposing relations. On a complete output grid, after identifying all cells by the shifts, there is a single invertible label for each spatial index, the same in all three directions. Equation \eqref{output} imposes the entire table in the endomorphism ring of one cell. By \eqref{cell} this is a positive-dimensional corner. Section~\ref{limits} now forces halting at that input. This works for every output tick, with no need for a uniform error estimate over ticks.

To check the restrictions of the labels, first fix a grid and identify all its cells as above. Commutation with the shifts in directions distinct from $i$ makes the operator $G_i$ depend only on $x_i$. On cells with $x_i=x_j$ the imposed equality gives a common function $g(x)$ for all spatial directions. Each value is invertible by the relations with $H_i$, since $M$ acts as identity there. The field $U$ describing the output signal is constant on the entire spatial slice, hence at a marked final time it is one even at triples far from the origin. It follows that every triple in the table imposes the identity $g(a)g(b)=g(c)$ on the same module. All labels exist on that grid by the delay in the printing rule. Each fixed input has its own output time, as printing the table does not require solving it.

\subsection{Bounded approximations}

Suppose all inputs halt. For cutoff $L$ take a direct sum over addresses $a\in[0,L]^8$ with multiplicity $m_L 2^{8L-\sum_j a_j}$. Choose $m_L$ divisible by the dimensions of the finitely many table solutions needed through time $L$. Counters, zero tests and sum tests are diagonal with the intended values. Use zero on the kernel and half the reciprocal elsewhere for the variable representing $L_j/2$, whose norm is at most one. Between levels $r+1$ and $r$ for a single counter, map two copies of the first space isometrically onto the second by the two inclusions and their adjoints, using zero on missing transitions. The only defect in the single-counter equations is the missing range at $r=L$, of relative dimension $1/(2^{L+1}-1)$. The equality recursions are exact since they only lower positive indices before restoring them.

Use common ordered bases at equal address sums for the shifts and zero for missing targets. Commutations across directions hold since the pairs are disjoint. Any inverse defects are supported at cutoff slices. On complete grids $h\le L$ use the actual symbols and signal. For marked final ticks repeat signed permutation solutions of the table, assigning unused labels the identity subject to the prescriptions, with adjoints for inverses. On unmarked grids use identity except at label one, which receives $-I$. Outside complete grids take cell variables zero. The partial grids $h>L$ have total relative dimension at most $\sum_{h>L}(h+1)^4 16^{-h}$, since their address sums are $4h$ and the total dimension is at least $m_L2^{8L}$. All cell equations are exact off these partial grids. Every variable has norm at most one and the normalized residual ranks tend to zero, proving the claims about $\mathcal S_e$.

We give the normalization behind these estimates. Before multiplying by $m_L$ the total dimension is
\[
                  \left(\sum_{a=0}^L 2^{L-a}\right)^8
                    =(2^{L+1}-1)^8 .
\]
For any specified coordinate the relative dimension of its top slice is exactly $1/(2^{L+1}-1)$. An address with all four pair sums $h$ has multiplicity $m_L 2^{8L-4h}$, and at most $(h+1)^4$ addresses have those sums. Hence all the incomplete grids together cost a fraction tending to zero. The counter and shift equations were imposed globally, so these are checked using the individual top slices, independently of membership in a grid. For the cell equations, every shift preserves pair sums or vanishes. Consequently a missing step cannot move a spurious symbol from a partial grid to a complete one, or from a nongrid address to a grid. The prescribed initial conditions and label tests are always masked by $M$. These observations account for every family of equations, including the off-grid equations for the shift inverses.

\section{Two alternatives and a graph}\label{alternatives}

Take a new idempotent $b$. Write $\mathcal S_e$ in its corner, requiring all its variables to equal $bXb$ and replacing constant identities there by $b$. In the complementary corner write the special table of Section~\ref{limits}, including inverse variables. This one rational system has an exact solution by contractions in a finite tracial factor for every $e$, by taking $b=0$. In any rank limit $A$ necessarily $b=1$, since a nonzero complementary corner would solve the forbidden table. Thus solvability in such a limit implies totality. For total $e$ the finite bounded approximations with $b=1$ suffice. There is no exact finite solution even in this case.

\subsection{A common condition excluding all positive characteristics}

Add a separate copy of the equations for a single counter on the \textbf{whole} space, independently of $b$. Its variables need not commute with the other systems. In the finite approximations of Section~\ref{counters} simply use the first counter again.

An exact solution by contractions exists in the same type $\mathrm{II}_1$ factor as the special table. Choose a partition of unity by projections $p_n$ of traces $2^{-n-1}$, for $n\ge0$. On $p_n$ take $C=2^{-n}$, $Z=\mathbf1_{n=0}$ and the variable $L/2$ equal to zero at $n=0$ and $1/(2(1-2^{-n}))$ otherwise. Split each $p_n$ into two equal-trace parts. Let $D_s$ be the sum over $n$ of partial isometries from $p_{n+1}$ onto part $s$ of $p_n$, and $B_s=D_s^*$. These are strongly convergent sums by orthogonality of the initial and final families. The equations follow on each summand.

Over any fixed odd characteristic, however, these equations are impossible in a nonzero rank limit. Indeed $Z$ has dimension $1/2$ by the same row and column isomorphism as before. Let $r$ be the multiplicative order of 2 modulo the characteristic. Apply the column $(B_1,B_2)^t$ iteratively, obtaining a column of all words in the two $B_s$ of length $r$ with a left inverse by iteration of the row. Every such word takes the image of $Z$ into the eigenspace of $C$ for $2^{-r}=1$. It also takes values in the image of $1-Z$ by its last applied map, so the word kills the image of $Z$. This contradicts injectivity of the iterated column.

\subsection{Bounded lifts and characteristic two}

We apply the sign construction of Section~\ref{signs}. Every contraction $X$ is $R+iS$ for two self-adjoint contractions. For either such contraction $R$ the matrices
\[
\begin{pmatrix}R&\pm\sqrt{I-R^2}\\
 \pm\sqrt{I-R^2}&-R\end{pmatrix}
\]
are self-adjoint involutions. Their average times $\operatorname{diag}(I,-I)$ is $\operatorname{diag}(R,R)$. Also $iI$ is the product of the three Pauli involutions in the order $X,Y,Z$. Hence doubling allows each variable to be represented by a fixed rational polynomial in involutions, called signs. Substitute these formulas with fresh signs, clear the denominators (only powers of two) and include each equation with all words reversed. The tracial solution and the bounded approximations give self-adjoint signs satisfying the new equations exactly or modulo negligible rank, respectively. Reversal gives the adjoint of the equation. Conversely any algebraic solution of the sign system gives the original system by evaluation.

By the sign-to-partition conversion of Section~\ref{signs} there is a finite list of partitions of identity by idempotents with specified conflicts (both products zero). Its properties are as follows.

\begin{itemize}
\item in any unital algebra with 2 invertible a solution recovers the required signs by identities,
\item a self-adjoint sign solution in a complex algebra with involution lifts after a fixed matrix amplification to partitions by self-adjoint idempotents,
\item using the optional characteristic-two provision of \cite[Theorem 9.1]{ganzfield}, there is no solution by idempotents in a nonzero ring of characteristic two.
\end{itemize}

For specificity, the construction pads each cleared equation after doubling to a power of two of signed words by cancelling pairs. Joint diagonal sign sectors select the words and commuting flips give a projection $Q$ averaging the sectors. The conflict of $Q$ with $WQW^{-1}$ for the sectorwise word $W$ enforces both the equation and its reversal. The signs used in the lift are sector diagonals, flips, blockwise letters and unitary conjugates of signs. The two doublings eliminating conjugacies in Section~\ref{signs} use self-adjoint block signs, and the outcome projections for commuting signs are products of commuting projections. Thus the second assertion applies also in the rank limit with adjoint, without requiring actual finite exact equations. Lists may be shortened to size three by splitting off the first two events and introducing a complementary pair for the remaining sum. In detail, a partition $(p_1,\ldots,p_n)$ with $n>3$ becomes $(p_1,p_2,r)$, $(r,s)$ and $(s,p_3,\ldots,p_n)$, with $r=1-s$ the remaining sum. Retain the original pairwise conflicts. Iterate.

Here is an explicit implementation of the characteristic-two provision. Add a disjoint system of partitions from the parity square \cite{mermin}. There is a binary event for each entry in a square of order three. Give every row and column a partition into the four bit strings of a fixed parity. Impose the conflicts identifying the marginals with the corresponding binary events. Five contexts have parity zero and the last column has parity one. Equivalently, for self-adjoint signs, their commuting products are positive on five contexts and negative on the last column. For the tracial lift use the following matrix of signs, with $X_0,Y_0,Z_0$ the Pauli matrices above and $I=I_2$:
\[
 \begin{pmatrix}
 X_0\otimes I&I\otimes X_0&X_0\otimes X_0\\
 I\otimes Z_0&Z_0\otimes I&Z_0\otimes Z_0\\
 X_0\otimes Z_0&Z_0\otimes X_0&Y_0\otimes Y_0
 \end{pmatrix}.
\]
In each context the signs commute. In the last row the product of the first two entries is $Y_0\otimes Y_0$ since $X_0Z_0=-iY_0$ and $Z_0X_0=iY_0$, whereas in the last column it is $-Y_0\otimes Y_0$. These relations give the desired joint partitions by spectral projections, with bit one denoting the negative sign. A tensor amplification by four realizes this system alongside any previous model.

In characteristic two each individual bit-one idempotent is the sum of the joint parts carrying that bit, by the marginal argument, which uses no division. Hence the sum of the three bit-one idempotents in a context is its prescribed parity times the unit. Summing the six identities gives zero on the left since each cell occurs twice, and one on the right. This is impossible in a nonzero unital ring. The argument has no adjoint or commutativity requirement beyond the partition relations.

\section{Three colors and exact graph values}\label{colour}

\subsection{Encoding an event by two binary choices}

We give a reduction from partitions to graph coloring. For related reductions of synchronous games see \cite{harris,harrisapprox}. A three-color model of a graph $X$ assigns one three-part partition to each vertex, with equal colors conflicting between adjacent vertices. On an edge $P,Q$ the two partitions commute. Indeed $P_i Q_a P_j=0$ for $i\ne j$ and $a=i,j$, hence also for the third color by summing. On a triangle all partitions commute, and the product of their sums leaves only permutation terms. Thus every color sums to identity across a triangle.

Start with a palette triangle $A,B,C$. A binary vertex $x$ allowed colors $A,B$ has a triangle $x,y,z$ with matching edges $xC,yA,zB$. For fixed colors $i,j$ let $a,b,c$ be the color-$i$ parts of the palette and $p,q,r$ the color-$j$ parts of the second triangle. Then $[p,c]=[q,a]=[r,b]=0$ by adjacency. Thus $apb=a(1-q-r)b=0$ and likewise $bpa=0$. Together with $[p,c]=0$ this gives commutation of $p$ with the palette. Conversely for a scalar palette, either permitted color of $x$ extends to a permutation on the second triangle respecting the matching. Use the first choice on an idempotent and the second on its complement. Relabel for other allowed pairs.

Here is the justification for the commutation statements in this construction. On any edge every part $Q_a$ is block diagonal for the three projections $P_i$ by the identity $P_iQ_aP_j=0$ for $i\ne j$. Specifically, for $a=i$ the first two factors have zero product. For $a=j$ the last two do. Summing over $a$ gives $P_iP_j=0$, so the remaining term vanishes as well. The same proof uses idempotents. On a triangle the row sums may therefore be multiplied and reordered. Each surviving product uses each color once. For the two matched triangles above the palette idempotents of color $i$ satisfy $a+b+c=1$. Since $q$ commutes with $a$ and $r$ with $b$,
\[
                  aqb=qab=0,\qquad arb=abr=0 .
\]
These vanishings give $apb=0$ and the reverse order follows identically. Together with $[p,c]=0$ they make $p$ diagonal relative to $a,b,c$. Repeating over colors proves commutation with every palette entry. This calculation is needed because products from different contexts need not generally commute.

For every event $p$ create an adjacent pair $p_B,\bar p_B$ with allowed colors $A,B$, and an adjacent pair $p_C,\bar p_C$ allowed $A,C$, each vertex with its own auxiliary triangle. Add edges $p_B\bar p_C$ and $\bar p_B p_C$. In any model restrict to a nonzero palette permutation summand. The binary vertices preserve it. On it the two color-$A$ parts in each pair are complementary by the triangle with the forbidden palette vertex. The cross edges identify the $A$ parts of $p_B,p_C$ since each annihilates the other's complement. This is the recovered $p$.

A conflict of $p,q$ is now imposed by $p_B q_C$. For a singleton $p$ add the edge from $p_B$ to palette $B$. For a binary list use the two cross edges identifying $p$ with $1-q$. For a triple $(p,q,r)$ put a triangle on $p_B,q_C$ and a fresh vertex $t$, also adjacent to $\bar r_B,\bar r_C$. The triangle determines the parts of $t$, so they too preserve the palette summand. They are $1-p-q,p,q$. The two extra edges say $(1-p-q)(1-r)=pr=qr=0$ in both orders, giving $r=1-p-q$. Conversely a partition solution extends by the displayed formulas with scalar palette, preserving self-adjointness.

For the binary list $(p,q)$ the cross edges just mentioned are $p_B q_C$ and $\bar p_B\bar q_C$. They give $pq=0$ and $(1-p)(1-q)=0$, hence $p+q=1$. For the triple, in palette order the first two rows are
\[
                     (p,1-p,0),\qquad(q,0,1-q).
\]
Subtracting these from the column sums yields the asserted row for $t$. On a palette summand the unit in all these formulas is the idempotent of that summand. At least one summand is nonzero because the palette permutation products sum to one. Restriction is legitimate for the binary vertices and for $t$ by the preceding commutations and the formula for its row. No assumption about a scalar palette on the original space was made in the reverse direction.

\subsection{The graph of three copies}

Finally form $J$ with vertices $(v,i)$ for $v\in V(X)$ and $i\in\mathbb Z/3$. Each fiber is a triangle, and equal indices are adjacent across edges of $X$. Set $G=\overline J$. From a projection model $p_{v,i}$ of $X$ in a finite tracial algebra obtain a commuting three-coloring of $J$ by giving $(v,i)$ color $c$ with projection $p_{v,i+c}$. Averaging as a direct sum over the three colors gives projections of trace $1/3$ orthogonal on edges of $J$. Thus $T(G)\le3$ and $\vartheta(G)\le3$, the latter by using the projections scaled by $\sqrt3$ in tracial $L^2$ with handle the identity. The triangles and $\alpha\le\Theta\le\vartheta$, $\alpha\le T$ force all the claimed equalities at three.

The fractional Haemers bound is the infimum of $d/l$ for rank-$l$ idempotents in dimension $d$ with conflicts on edges of $J$. Factor a fitting matrix into blocks $V_iU_j$ through its rank space and use $U_iV_i$, or reverse this step. Requiring orthogonal projections gives $P$. At ratios tending to three, the triangle sums become identity in a rank limit since each sum is an idempotent of rank $3l$. This gives a three-color model of $X$. For the program system of Section~\ref{alternatives} the preceding extraction gives a solution in a nonzero corner, hence totality. Exact finite ratio three would likewise give an impossible finite solution.

In any fixed positive characteristic a sequence of ratios tending to three would give the same extraction in a nonzero corner. Characteristic two is excluded by the partition construction, and odd characteristic by the independent counter. Since the triangles force at least three, this proves strict excess.

\subsection{Restoring exact orthogonal representations}

For total $e$, the projection partitions in a rank limit give actual finite projections with errors of negligible normalized rank. Indeed average representatives with their adjoints, then restrict each to the kernel of its idempotence defect and extend by zero on its orthogonal complement. In finite order $d$ the three ranks for each $v$ sum to $d+o(d)$ along the ultrafilter. The lower bound follows from the sum equation. For the upper bound intersect the three images with the kernels of the other parts, losing $o(d)$ dimensions and getting orthogonal subspaces. Take the cyclic sum of the three projections at each $(v,i)$, starting with $i$, in dimension $3d$. Every rank is $d+o(d)$ and edge products have rank $o(d)$. Intersect each image with all neighboring kernels and trim to the smallest remaining dimension $d+o(d)$. This gives exact orthogonal representations with ratios approaching three. Hence $P=H=3$.

For the last step, if $R_i,R_j$ are orthogonal projections in the sense of being self-adjoint idempotents, then intersecting $\im R_i$ with $\ker R_j$ costs exactly $\rank(R_jR_i)$ dimensions. This follows by restricting $R_j$ to $\im R_i$. When there is a finite list of neighbors the cost of intersecting all their kernels is bounded by the sum of those ranks. Each new image remains a subspace of its original image, so doing this simultaneously preserves all orthogonalities. In using the ultralimit we choose one coordinate at a time where all finitely many relative errors are small. Thus the approximants obtained have genuinely zero off-edge products in the required positions, regardless of the rate of convergence in the original table construction.

\subsection{Completion of the separation and criterion}

We isolate the uses of the preceding constructions in order to separate their hypotheses. Start with any finite system as in Lemma~\ref{equations}. Apply Proposition~\ref{partition} to that system alone. Split the partitions into lists of size at most three, use the palette construction and form $J$ above. The tracial model gives the five values equal to three. If $H(G)=3$, the limit of the three idempotents in every fiber gives a partition of unity in a rank quotient. A nonzero palette summand then gives a solution of the polynomial equations in a corner of this quotient. The corner argument of Section~\ref{limits} identifies that ring with a rank quotient itself. Representatives would give the prohibited rank approximations. Thus assertion 5 implies assertion 1 by contraposition. This completes Theorem~\ref{criterion}. In particular the reduction to three colors in the criterion needs neither multiplication tables nor counters.

For Theorem~\ref{separation} use the obstruction supplied by Section~\ref{group} and take it together with the independent single counter and the parity square. Here we use the system of Lemma~\ref{equations} without the alternative involving the program $e$. Clear all denominators in that system before converting it to signs. The single counter has its own integral equations after the substitution $L=2L'$ and is imposed on the full unit. Its variables never enter the other polynomial equations. Consequently no vanishing denominator from another system interferes with the odd-characteristic exclusion. The exact tracial solution exists by the counter construction in the same factor, followed by the sign and parity amplifications. In characteristic zero the preceding contradiction applies. In any fixed positive characteristic the counter or the parity square excludes a model in the nonzero palette corner. This proves Theorem~\ref{separation}. Alternatively start with the special table of Section~\ref{limits}, which has precisely the same required properties.

In the program construction with both alternatives, the same reasoning gives a computable graph at threshold three for every $e$. We have proved the required promise at three and the equivalence of equality to totality there. To obtain all other rational thresholds we need a transfer that remains valid for limits and in positive characteristic.

\section{All rational thresholds}\label{kneser}

\subsection{The Kneser graph with three distinguished labels}

The representation below uses a multiple of the numerator and denominator of $q$, so no divisibility restrictions are imposed on $q$. The Kneser graph alone has the required value. Our use of it requires an equality statement for its idempotents, including along sequences approaching the infimum. We give the details since the idempotents can be arbitrarily far from self-adjoint.

For a fixed $q>2$ write $q=N/m$ with $m\ge2$ and $N\ge2m+2$. We apply the following construction to $J$. Begin with the Kneser graph on $m$-subsets of $[N]$, adjacent on disjointness. Split the labels into $A_0$ of size three and $B_0$ the rest. For each $v\in V(J)$ add vertices
\[
U_{v,P}\quad(P\subset B_0,\ |P|=m-1),\qquad
 W_{v,Q}\quad(Q\subset B_0,\ |Q|=m-2).
\]
Each is adjacent to the Kneser vertices disjoint from the union of $A_0$ and its indicated subset. Join $U_{v,P},W_{v,Q}$ for disjoint subsets, and $U_{v,P},U_{w,P'}$ for disjoint subsets when $vw$ is an edge. Call the complement of this new graph $G_q$.

Use an amplification by $N$ of the tracial algebra. On the three active coordinates use the projections of the commuting coloring of $J$ in direct sum over its colors, giving trace $1/3$ there. Give $U$ that projection and $W$ its complement, adding the indicated coordinates on $B_0$. Kneser vertices are coordinate projections. Each resulting trace is $m/N$, with every required orthogonality. This proves $T(G_q)\le q$. In finite dimensions a representation of $J$ by rank-$l$ orthogonal projections in dimension $3l+c$ similarly gives one in dimension $Nl+c$ with ranks $ml$. Use three $l$-spaces in the original ambient space for the active Kneser coordinates and choose any rank-$2l$ subprojection of each complementary projection for $W$. This proves $P(G_q)\le q$ in the total case by the preceding limits.

\subsection{Cyclic windows}

In the following argument dimension can mean the trace of a join, the ordinary dimension divided by the ambient dimension, or dimension in a rank quotient. All three have the modular law. If $D_{i,t}$ denotes the join or sum of $t$ successive windows starting at $i$, its join with $D_{i+1,t}$ is $D_{i,t+1}$ and their intersection contains $D_{i+1,t-1}$. Therefore
\[
 \dim D_{i,t}+\dim D_{i+1,t}
 \ \ge\ \dim D_{i,t+1}+\dim D_{i+1,t-1}.
\]
This requires no claim that the intersection consists only of the shared windows.

For the tracial lower bound take a tracial representation of ratio $\lambda$ restricted to the Kneser vertices. Each range projection has trace $a=1/\lambda$ and zero meet with the join of its neighbors. In any cyclic ordering of the labels let $f(t)$ be the average dimension of the span of $t$ successive length-$m$ windows, meaning the trace of the join of their projections. The modular dimension law gives concavity of $f$ by shifting a string one step. Write $N=km+b$, $0\le b<m$, and $u=(k-1)m+1$, $s=N-2m+1$. Then $1<s<u$, $f(1)=a$, $f(u)\ge ka$ by disjoint windows and $f(s)\le1-a$ by the complementary window. The chord gives $1-a\ge (N-m)a/m$, as required.

The indices $1,1+m,\ldots,1+(k-1)m$ supply the $k$ disjoint windows in a string of length $u$. In a string of length $s$ the union has $s+m-1=N-m$ labels, leaving precisely one disjoint $m$-set. To add its dimension it is enough that its range be disjoint from the \emph{whole} neighbor sum, which is the defining condition for $T$. These facts yield the explicit estimate
\[
     1-a\ge f(s)\ge a+\frac{s-1}{u-1}(ka-a)
          =\frac{N-m}{m}a .
\]
Consequently $T(G_q)=q$. The inequality and the coordinate representation also give the same tracial and fractional values on the complement of the Kneser graph alone.

\subsection{Rigidity of idempotents at equality}

For completeness we prove the reverse transfer at the limiting ratio. Suppose the fractional Haemers bound over some fixed field equals $q$. This is the smallest possible value over that field by the same Kneser chord proof for finite-dimensional images of idempotents. A rank limit gives idempotents of rank $m/N$ with the edge conflicts, and the preceding dimension argument applies verbatim to their images as right modules. In each cyclic ordering equality in the chord forces affinity from $1$ to $u$, in particular $f(m+1)=2m/N$. Every contributing term is at least this by its disjoint endpoints, hence equal. Thus for disjoint $m$-sets $S,T$ the image of each $P_D$ with $D\subset S\cup T$ lies in the image of $P_S+P_T$, by ordering $S,T$ consecutively with $D$ as an intermediate window. Here $P_S$ denotes the Kneser idempotent. Apply this also to the transposed family. Therefore $P_S+P_T$ depends only on the union, since any two resulting idempotents have equal images and equal transposed images and hence are equal.

To see the intermediate-window assertion, order $S$ so that $S\cap D$ is its final segment, and $T$ so that $T\cap D$ is its initial segment. Then $D$ is a window in the string from $S$ through $T$. The first and last images already have combined dimension $2m/N$. Equality of dimensions in an inclusion of summands forces the intermediate images into their sum. For another disjoint pair with the same union we therefore have both inclusions, and the same holds after transposition.

If $B,C$ are disjoint $(m-1)$-sets avoiding both $i,j$, union invariance yields
\[
             P_{B+i}+P_{C+j}=P_{B+j}+P_{C+i}.
\]
For bases differing by a single exchange, their union together with $i,j$ uses $m+2$ labels. At least $m$ labels remain, sufficient for the common disjoint base. This accounts for independence of the difference below.

Define $D_{ij}=P_{B+i}-P_{B+j}$ for an $(m-1)$-set avoiding $i,j$, where $+$ adjoins a label. This is independent of $B$ by comparing complementary sums for disjoint bases. Bases differing by one exchange have a common disjoint base, and exchanges connect all bases. The differences add along triples using one common base. If $S$ avoids $i,j$, choose a base disjoint from $S$ to see that $P_S$ kills $D_{ij}$ on both sides. If $S$ contains both, use a disjoint $T$ and a base in $(S\cup T)\setminus\{i,j\}$. The sum $P_S+P_T$ fixes $D_{ij}$ on both sides while $P_T$ kills it. Products of differences on disjoint pairs vanish by choosing the first base to avoid the second pair.

For distinct $i,j,k$ set $E_i=D_{ij}D_{ik}$. Changing either auxiliary index does not affect the product by the disjoint-pair rule. This connects all choices, including reversal. Choosing $j$ inside $S$ if $i\in S$, outside otherwise, gives $P_SE_i=E_iP_S=\mathbf1_{i\in S}E_i$. Hence $D_{ij}E_i=E_i$, and the $E_i$ are idempotents annihilating one another. On the complementary idempotent all products of differences vanish, by the disjoint-pair rule, the definition of $E_i$ and $D_{ij}^2=D_{ij}(D_{ik}+D_{kj})=E_i+E_j$. Thus the square of every restricted $P_S-P_T$ is zero by exchanging labels. For disjoint $S,T$ the square is their restricted sum, forcing each restricted idempotent to vanish. So $P_S=\sum_{i\in S}E_i$ and the $E_i$ all have rank $1/N$ by exchanges.

Here are two details of the last algebraic step. For auxiliary indices $j,k$ one can replace $k$ by $l$ distinct from $i,j,k$, since the change is $D_{ij}D_{lk}=0$ up to sign. The same argument changes the first auxiliary index, so the product is independent of the ordered choice, using a spare index to interchange the two. For $P_SE_i$ choose the first auxiliary index on the same side of $S$ as $i$. For $E_iP_S$ choose the last index that way. This yields the two-sided action used above. The restrictions to the complementary idempotent $I-\sum_i E_i$ are legitimate because the $E_i$ commute with every $P_S$. In that corner the square of a difference of disjoint-set projections is their sum even in characteristic two. Multiplication by either idempotent then forces it to be zero. This proof involves no division by $m$, $N$, or a difference of field elements. The dimensions $1/N$ are real rank values.

\subsection{Recovering the three active coordinates}

Write $V$ for the active coordinate module of dimension $3/N$. Each additional idempotent has both-sided support in its indicated coordinates and $V$ because all other coordinates are covered by Kneser neighbors. Hence
\[
\dim(V\cap\operatorname{im}U_{v,P})\ge 1/N,\qquad
 \dim(V\cap\ker W_{v,Q})\le 1/N.
\]
For disjoint $P,Q$ the first module is included in the second and therefore equal. Single exchanges of $P$ have a common disjoint $Q$, so the first module is independent of $P$. Write it as $L_v$. Choosing disjoint $P,P'$ shows $U_{v,P}$ kills $L_w$ for adjacent $v,w$. Restrict to $V$ and project the output onto $L_v$ by any splitting. This gives rank-$1/N$ idempotents on $V$ with all conflicts of $J$. On each triangle they sum to the identity of $V$ by faithfulness. This is the forbidden three-color model unless the characteristic is zero and $e$ is total. In characteristic zero one may work over the complex numbers from the outset by field invariance. The argument applies unchanged at a single finite order, ruling out attainment at $q$ in all cases.

Indeed the excluded coordinates for a $U$ number $N-m-2\ge m$ and those for a $W$ number $N-m-1$. Each is covered by an $m$-set consisting entirely of excluded coordinates. For $U$ the contribution outside $V$ has dimension at most $(m-1)/N$, leaving at least $1/N$ in $V$. For $W$ the support space has dimension $(m+1)/N$. Its kernel inside that space has dimension $1/N$, yielding the other inequality. The common disjoint $Q$ exists because after removing a union of $m$ labels in $B_0$ there remain $N-3-m\ge m-1$. Two disjoint choices of $P$ exist since $N-3\ge 2m-2$. These counts also cover $m=2$, when $Q$ is empty.

For precision, choose a retraction from the ambient module onto $L_v$, let the additional idempotent $U_{v,P}$ act on $V$, and compose with the retraction and inclusion back into $V$. The resulting map fixes $L_v$ pointwise and has image $L_v$. For a fixed $P$ and any neighbor $w$, the module $L_w$ lies in the image of $U_{w,P'}$ for a disjoint $P'$. The product of the two additional idempotents vanishes. Hence the retracted map kills $L_w$ and the edge identities hold in both orders. The palette extraction now takes place first in the active corner and then in a nonzero subcorner. Both reductions preserve the class of rank quotients. At $q=3$ one simply retains the original graph of Section~\ref{colour} to preserve the clique and coloring conclusions.

If $e$ is total, for every $\epsilon>0$ there is a rational fitting matrix with ratio below $q+\epsilon$, by field invariance. Reduce its rational factorization modulo any prime avoiding its finitely many denominators. The identity blocks and zeros persist, and the rank cannot increase. Thus the infimum over positive characteristics equals $q$, as claimed.

\section{Complexity upper bounds and the endpoint two}\label{upper}

\subsection{Finite-dimensional searches}

Fix integer sizes $D,t>0$. For fractional Haemers, use Lemma~\ref{fits} with factor matrices $U_i,V_i$ and the relations $V_iU_i=I_t$, $V_iU_j=0$ on ordered edges of $J$. For projective rank one adds $V_i=U_i^*$. Real and imaginary parts make these finite real algebraic systems over the rationals. Thus for fixed sizes their feasibility is decidable by real quantifier elimination \cite{tarski}. This does not require an a priori bound on the least feasible size.

For $R=H$ or $P$ the strict upper cut $R<r$ at rational $r$ is computably enumerable by finite-dimensional existential real algebra, enumerating sizes and using real and imaginary coordinates. This gives $\Pi^0_2$ membership for $R\le q$ by testing every $q+1/k$, and also for $R=q$ by excluding $R<q$.

\subsection{Countable moment constraints}

For the comparison with $T$ we need one extra argument. By \cite[Definition 4.14 and Proposition 4.15]{ggl}, $T$ is the infimum over $\lambda$ allowing projections $E_i,F_i$ in a tracial von Neumann algebra with
\[
\begin{gathered}F_iE_j=0\ \text{on ordered distinct nonedges},\\
 \tau(F_i)\ge\tau(E_i)\ge 1/\lambda,\qquad
 \|E_i(1-F_i)\|<1 .\end{gathered}
\]
Here is a direct verification at the level of infima. A family satisfying the norm conditions has $\im E_i\cap\ker F_i=0$. As all the neighbor images lie in $\ker F_i$, one can trim the $E_i$ to the common trace $1/\lambda$ in a diffuse factor and obtain a tracial representation. Conversely let $p_i$ be projections for a tracial representation of ratio $\lambda_0$, let $Q_i$ be the join of the neighbors and take $F_i=1-Q_i$. The trace identity gives $\tau(F_i)\ge1/\lambda_0$. In the $p_i$ corner the positive contraction $p_iQ_i p_i$ has no eigenspace at one since the two ranges have zero intersection. Its spectral projection $E_i$ for $[0,r^2]$ has trace tending to $1/\lambda_0$ as $r$ increases to one. It satisfies
\[
                 \|E_i Q_i\|^2=\|E_i Q_i E_i\|\le r^2 .
\]
Thus every larger ratio is feasible, with a common $r<1$ because there are finitely many vertices. This also justifies using rational bounds for the norm and the ratio in a test for strict separation.

Fix rational $\lambda>0$ and replace the last strict bound by a fixed rational bound $r$ with $0<r<1$, using $\le r$. Existence is a $\Pi^0_1$ condition. Indeed take complex moments in the closed unit disk indexed by words on self-adjoint letters, with unit moment one. Require traciality, adjoint consistency, all projection and zero identities in all word contexts and the trace inequalities. Require positivity on $a^*a$ and on
\[
a^*\big(r^2 I-X_i^*X_i\big)a,\qquad X_i=E_i(1-F_i)
\]
for every polynomial $a$ over the Gaussian rationals. Every finite subsystem is decidable by real closed field quantifier elimination. If all are feasible, compactness supplies a joint moment functional. Positivity extends to complex polynomials by continuity on finite coefficient spaces. In the GNS construction each letter acts contractively since it is a projection, and the displayed inequalities enforce the norm bounds. The vector state is tracial by the word identities and extends as a normal trace to the generated von Neumann algebra by bounded strong density. This proves the equivalence.

Consequently $T<R$ holds exactly when there are positive rationals $\lambda<s$ and a rational $r\in(0,1)$ such that the last system is feasible and $R\ge s$. The inner test is $\Pi^0_1$, giving $\Sigma^0_2$ membership. Taking the complement gives the desired $\Pi^0_2$ upper bound because $T\le R$. The lower bounds all follow from the reduction of totality, a $\Pi^0_2$-complete predicate. For example any $\forall n\,\exists t\,B(e,n,t)$ with decidable $B$ is totality of the program searching for such a $t$ on input $n$. This proves the upper bounds and the hardness assertions.

\subsection{The sharp lower endpoint}

For completeness consider threshold tests at or below two. If $J$ has no edge then $H=P=T=1$. If it is bipartite with an edge, an ordinary two-coloring gives $P\le2$ and the edge gives $T\ge2$, proving equality. If $J$ has an odd cycle of length $2l+1$, write $U_i$ for the successive projection ranges of a tracial representation and $a$ for their common dimension. The join of $U_{2j}$ and $U_{2j+2}$ has dimension at most $1-a$ because both are neighbors of the intervening vertex. Consequently
\[
                  \dim(U_{2j}\cap U_{2j+2})\ge3a-1 .
\]
Passing from $U_{2j}$ to its intersection with $U_{2j+2}$ costs at most $1-2a$ in dimension, and the same upper bound on loss applies to any subspace given by a subprojection of $U_{2j}$ by modularity. Iterating gives
\[
           \dim\left(\bigcap_{j=0}^l U_{2j}\right)
                   \ge a-l(1-2a).
\]
The first and last spaces have zero intersection since they are adjacent. Hence $T\ge 2+1/l$, and both finite parameters exceed two. Ordinary bipartiteness and the edge test therefore decide the four questions at every rational threshold at most two.

The reductions above are computable on finite encodings with all fixed constants held fixed. Applying the usual completeness of totality \cite{soare} completes Theorem~\ref{threshold}. In particular the endpoint and the threshold theorem concern exactly the same definition of the invariant, with no promise on finite attainment at the endpoint.

\end{document}